\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{tikz}
\definecolor{ink}{HTML}{163D5A}
\definecolor{sea}{HTML}{006C70}
\definecolor{rust}{HTML}{9E431A}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdfauthor={Jack Ryan},pdftitle={Exponential exact stabilizer rank and lower bounds for approximate stabilizer rank}}
\newcommand{\idea}{\par\smallskip\noindent\textbf{\textcolor{sea}{Idea of the proof.}}\enspace}
\newcommand{\stage}[1]{\par\medskip\noindent\textbf{\textcolor{ink}{#1}}\enspace}
\newcommand{\parthead}[2]{\clearpage\noindent{\color{sea}\sffamily\bfseries PART #1}\par
\smallskip\noindent{\color{ink}\Large\bfseries #2}\par\smallskip{\color{sea}\hrule}\medskip}
\newcommand{\gateH}{\mathsf H}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{corA}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{hypA}{Hypothesis A}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\pp}{\mathfrak p}
\newcommand{\soft}{\operatorname{soft}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\etam}{\eta_{\max}}
\title{\color{ink}Exponential exact stabilizer rank and\\lower bounds for approximate stabilizer rank}
\author{Jack Ryan}
\date{\small\href{https://orcid.org/0009-0004-6846-7480}{ORCID 0009-0004-6846-7480}\quad
\href{mailto:therealjackryan14@gmail.com}{\texttt{therealjackryan14@gmail.com}}\\[4pt]13 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How many stabilizer states are needed to express a tensor power of a quantum state? For every fixed non-stabilizer vector $\psi$ on finitely many qubits, we prove $\chi(\psi^{\otimes n})\ge 2^{c(\psi)n}$ for some $c(\psi)>0$ and every $n\ge1$. This exact theorem is verified in Lean 4 using OpenAI's spectral plane theorem. We also quantify the geometric gap in the proof and bound the $T$-state exponent in terms of the size of a witness.

For $\psi_0$ equal to the $T$ or $\mathrm{CCZ}$ magic state, we obtain a lower bound even when the sum may have Euclidean error $\delta$. Assuming Theorem A.1 and the rules of Section A9 of the December 2026 preprint by OpenAI on adelic comparison, there are $a,c,\gamma>0$ such that $\chi_\delta(\psi_0^{\otimes n})\ge\gamma\min\{2^{cn},\delta^{-c/a}\}$ for $0<\delta<1$. This gives exponential growth at error $2^{-an}$ and superpolynomial growth at error $2^{-n^\varepsilon}$ for every fixed $0<\varepsilon<1$. We construct an exactly preparable dyadic witness and charge the norm of the entire approximant, allowing arbitrary cancellation among its stabilizer terms.

The constants are ineffective. We show why the resulting rates fall short of known amplification and why robust bounds for products of shared indices alone cannot separate them from stabilizers. We characterize robustness against tensors of low geometric value by a large-parameter limit. Exponential approximate rank at fixed positive error remains open.
\end{abstract}

\section{How much does a small error buy?}

A Clifford circuit can propagate a stabilizer state efficiently. A circuit with $n$ additional $T$ gates can consume $n$ copies of
$\ket T=(\ket0+e^{i\pi/4}\ket1)/\sqrt2$ instead. If we express that resource as a short linear combination of stabilizer states, we can propagate the terms separately. This is why Bravyi, Smith and Smolin \cite{BSS} asked whether the number of terms must grow exponentially, and why allowing error matters for the simulators of Bravyi and Gosset \cite{BG} and their collaborators \cite{BBCCGH}. A lower bound on this number limits one strategy for simulation.

The \emph{exact stabilizer rank} $\chi(u)$ is the least number of stabilizer states whose span contains $u$. For a unit vector $\psi$, the \emph{approximate stabilizer rank} $\chi_\delta(\psi)$ is the least number whose span comes within distance $\delta$ of $\psi$. The approximating vector need not have norm one (Definition~\ref{def:chi}). The coefficients are arbitrary complex numbers. Sinha and Lovitz \cite{SL} relate the length of an expansion to stabilizer extent, which measures the cost of its coefficients after optimizing over expansions. Their lower bound of order $n^2/\ln n$ holds even with fixed error. How far can we move away from zero error and still force exponentially many terms?

\stage{1. Exact sums and a triangle.}
Think of the amplitudes of a $3b$-qubit vector $\Phi$ as a table with three addresses $x,y,z$ of $b$ bits each. Write one address on each edge of a unit equilateral triangle. Each corner reads the two addresses meeting there. The resulting three-party tensor $\hat\Phi$ keeps every amplitude once and sets inconsistent entries to zero. A \emph{price} assigns a number to such a tensor. Sending a shared bit along a unit edge costs $\ln2$, taking independent copies adds their prices, and adding $k$ tensors costs at most the largest price plus $\tfrac32\ln k$.

Why should this help? Stabilizer phases involve at most two bits at a time, so a corner can remove each phase locally. What remains is a set of linear constraints, and a dimension count bounds the price by $3b\ln2$. In contrast, the planar prices of OpenAI \cite{EG} force some tables above that ceiling. In fact the supremum of the price divided by $b\ln2$ is at least $3+(2\sqrt3-3)/4$. Repeating a table multiplies the gap by the number of copies. Only exponentially many stabilizer terms can pay for it. Part~I proves that every non-stabilizer qubit vector, even one on many qubits, can supply such a table. It also converts the gap into an exponent for $\ket T$ in terms of the table size (Section~\ref{sec:tquant}).

\stage{2. Allowing cancellation.}
For fixed $n$, a target outside every span of $k$ stabilizer states has positive distance from their finite union. How small can that distance be? A Gram determinant estimate (Proposition~\ref{prop:doubly}) loses a factor exponential in $nk$. For exponential $k$ this guarantees only doubly exponentially small errors, such as $\delta<2^{-n2^n}$. A related difficulty is that the best fit in a fixed span may use exponentially large coefficients that almost cancel. Charging the size of each term can swamp the price gap. Part~II uses the local functional $P=P_{v_1,\lambda}$ of OpenAI \cite{AC} in a different order. Approximate the coefficients of $v=\sum_j c_j\sigma_j$ by numbers in $\Q(e^{i\pi/4})$. First apply the geometric price $H$, which ignores each nonzero scalar, and sum the terms. Only then pay $\lambda\ln\|v\|_2$ for the whole sum, passing to the limit by continuity of the local functional. Since $\|v\|_2\le1+\delta$, this costs at most $\lambda\ln(1+\delta)$ regardless of the largest coefficient.

The residual error is a separate tensor. Its price can be high, but its norm contributes at most $\lambda\ln\delta$. At $\delta=2^{-an}$ this is a negative term linear in $n$, large enough to remove the residual from the comparison. A fixed, exactly preparable table transfers this estimate to both $\ket T$ and $\ket{\mathrm{CCZ}}=\mathrm{CCZ}\ket{{+}{+}{+}}$ without increasing the error. At larger errors we use fewer copies of the table (Figure~\ref{fig:tradeoff}).

\stage{3. Why even one percent is different.}
For $\delta=0.01$ the residual discount stays constant at fixed $\lambda$. Three results in Part~III pinpoint the difficulty. First, a Bell-pair or GHZ construction already matches the price of any fixed product of shared indices up to a bounded loss on all powers. The robust theorems of \cite{ATG} for these targets alone cannot force growing rank by this comparison. Second, Kalra--Sinha amplification \cite{KS} would need $c/(2a)>1$, whereas our chosen rates give less than $0.02$. Third, letting the norm penalty grow leads to a precise test. For an envelope $p_\lambda$ defined in Part~III, the condition
\[
\liminf_{\lambda\to\infty}p_\lambda(\hat\Phi)>3b\ln2
\]
is equivalent to constant-error separation from \emph{all tensors of small geometric price}. For a witness prepared by Clifford$+T$ gates this would imply the desired $T$-state rank bound. We do not know whether any witness passes the test.

\subsection{Statements and comparison}

We use natural logarithms for all prices. We write $\log_2 x=\ln x/\ln2$ explicitly when counting bits or reporting base-two exponents. In particular the ceiling $3b\ln2$ is $3b$ bits.

\begin{theorem}[Exact dichotomy]\label{thm:exact}
Let $\psi\in(\C^2)^{\otimes m}$. If $\psi$ is a multiple of a stabilizer state, including zero, then $\chi(\psi^{\otimes n})\le1$ for all $n\ge1$. Otherwise there is $c_0=c_0(\psi)>0$ such that
\[
\chi(\psi^{\otimes n})\ge 2^{c_0n}\qquad(n\ge1).
\]

\end{theorem}

\begin{theorem}[Approximation under Hypothesis A]\label{thm:main}
Assume Theorem~A.1 and the continuity and ordinary-sum rules of Section~A9 of \cite{AC} over $K=\Q(e^{i\pi/4})$, as specified in Section~\ref{sec:prelim}. There are common constants $a,c,\gamma_0>0$ such that for each $\psi_0\in\{\ket T,\ket{\mathrm{CCZ}}\}$, every $n\ge1$ and every $0<\delta<1$,
\[
\boxed{\displaystyle\chi_\delta(\psi_0^{\otimes n})\ge\gamma_0\min\{2^{cn},\delta^{-c/a}\}.}
\]
The constants are ineffective. Our choice satisfies $c/(2a)<0.0194$. For the scope beyond these states see Remark~\ref{rem:general}.
\end{theorem}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Error & Benchmark & Lower bound here & Verification or status\\
\midrule
$0$ & exponential \cite{Ry,LZ} & $2^{c_0 n}$ & Lean 4, exact theorem\\
$<2^{-n2^n}$ & exact theorem & $2^{c_0 n}$ & paper, Gram estimate\\
$2^{-\omega(n)}$ & nearly quadratic$^*$ & $\Omega(2^{cn})$ & paper, Hypothesis A\\
$2^{-an}$ & nearly quadratic & $\Omega(2^{cn})$ & paper, Hypothesis A\\
$2^{-n^\varepsilon}$ & nearly quadratic & $2^{\Omega(n^\varepsilon)}$ & paper, Hypothesis A\\
$n^{-C}$ & nearly quadratic & $\Omega(n^{Cc/a})$ & paper, Hypothesis A\\
fixed $0<\delta<1$ & nearly quadratic & no improvement & exponential open\\
\bottomrule
\end{tabular*}
\caption{Lower bounds for $\ket T^{\otimes n}$. The nearly quadratic benchmark is $\Omega(n^2/\ln n)$ \cite{MT,SL}. Here $0<\varepsilon<1$ and $C>0$ are fixed. $^*$The superlinear exponent row includes errors small enough for the stronger Gram estimate. The exact result is restated from \cite{Ry}.}
\label{tab:regimes}
\end{table}

\begin{corA}[Three error regimes]\label{cor:regimes}
Under Hypothesis~A, with $a,c$ as in Theorem~\ref{thm:main} and $\psi\in\{\ket T,\ket{\mathrm{CCZ}}\}$, the following bounds hold.
\begin{enumerate}
\item[(i)] \emph{Single-exponential error.} $\chi_{2^{-an}}(\psi^{\otimes n})\ge\Omega(2^{cn})$. This moves the error scale of exponential lower bounds from doubly exponential, $2^{-n2^n}$, to single-exponential, $2^{-an}$. This conditionally addresses \cite[Problem~58]{KS} at the single-exponential $2^{-O(n)}$ scale, though with an ineffective exponent $a$.
\item[(ii)] \emph{Sub-exponential error.} For fixed $\varepsilon\in(0,1)$, $\chi_{2^{-n^\varepsilon}}(\psi^{\otimes n})\ge2^{\Omega(n^\varepsilon)}$. In particular this exceeds every polynomial in $n$.
\item[(iii)] \emph{Inverse-polynomial error.} For fixed $C>0$ and $n\ge2$, $\chi_{n^{-C}}(\psi^{\otimes n})\ge\Omega(n^{Cc/a})$. For $C>2a/c$ this exceeds the $\Omega(n^2/\ln n)$ bound of \cite{SL}, and every prescribed polynomial degree is exceeded once $C$ is large. The threshold degree $2a/c$ is ineffective. Proposition~\ref{prop:ks} shows $2a/c>50$.
\end{enumerate}
\end{corA}

\stage{Context for Table~\ref{tab:regimes}.}
The exponential-growth question following Conjecture~1 of \cite{BSS} is distinct from their question about which states minimize rank. The latter remains outside our results. Theorem~\ref{thm:exact} covers $\ket T$ and $\ket{\mathrm{CCZ}}$. For earlier bounds see \cite{PSV,MT,SL} and for tomography see \cite{Du}. The exact $T$-state bound already follows from \cite{EG} via the tripartite stabilizer normal form \cite{BFG} and Clifford$+T$ density. Here we give one lift that also works for the arithmetic argument, and prove the dichotomy for arbitrary fixed vectors. Liu and Zhou \cite{LZ} give explicit exact exponents by a different argument. For comparison, upper bounds for $\ket T^{\otimes n}$ include $O(2^{0.3963n})$ for exact rank \cite{QPG} and $O(\delta^{-2}\cos(\pi/8)^{-2n})$ for approximate rank \cite{BBCCGH}.

\subsection{Verification scope, dependencies and provenance}

\stage{Part I.}
The Lean~4 release \cite{Ry} checks the statement of Theorem~\ref{thm:exact} for general vectors and the $T$ specialization. Its full build imports OpenAI's \texttt{matrix\_spectral\_plane} from \cite{EG} at revision \href{https://github.com/openai/math/tree/3344da59991ed94f9ba711217b29c1d760badfa6/lean}{\texttt{3344da59}}. The recorded axiom checks for the public statements list only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
Lean declaration & What it establishes\\
\midrule
\texttt{Solution.stabilizer\_rank\_exponential} & All finite qubit sets, non-stabilizer case\\
\texttt{Solution.tensor\_power} & Closure of stabilizers under powers\\
\texttt{Solution.standard\_form} & Affine support and quadratic phases\\
\texttt{Solution.t\_state} & Exact $T$ bound over $\C$\\
\texttt{Solution.t\_state\_field} & Field variant with $2\ne0$, $\omega^4=-1$\\
\texttt{StabilizerRank.ccz\_state} & Internal cubic-phase lemma, prices assumed\\
\bottomrule
\end{tabular}
\end{center}

The internal lemma in \texttt{StabilizerRank/Main.lean} concerns sufficiently large powers over fields of characteristic different from two, with fourth root of unity $\iota$ and planar prices supplied. It compiled with the release but had no separate statement or axiom audit. The complex CCZ corollary here uses the general theorem and the non-stabilizer check in Section~\ref{sec:stab}. The formal proof reduces to one qubit differently. Our reduction, the quantitative price gap and the resulting witness-size exponent are paper arguments.

\stage{Parts II and III.}
Theorem~\ref{thm:main}, Corollary~\ref{cor:regimes}, Propositions~\ref{prop:singleexp} and~\ref{prop:ks}, and Remark~\ref{rem:nof} use Hypothesis~A. Both December preprints \cite{AC,ATG} are unrefereed. Revision \href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1}{\texttt{0a7d702b}} includes OpenAI's Lean~4 formalizations of Theorem~A.1 and Lemma~A.6 of \cite{AC}, with names ending in \texttt{PeriodBounds.RationalTests.Stock.holds} and \texttt{HeightBound.Obstruction.holds}, respectively. We have not independently rebuilt those proofs. The witness construction in Section~\ref{sec:witness} uses the geometric rule (A0), scalar extension \cite[Proposition~3.1]{ATG}, planar geometry \cite{EG} and synthesis \cite{GS,KMM,AGR}. The flat comparison and the large-$\lambda$ equivalence use geometric properties alone, without the adelic product inequality. Parts II and III have no Lean verification in our release.

\stage{Where to start.}
For the geometric argument, Figure~\ref{fig:triangle} and Lemma~\ref{lem:cheap} explain the stabilizer ceiling. For the approximation argument, Lemma~\ref{lem:bypass} and Proposition~\ref{prop:singleexp} explain how to use a witness once it is available. For fixed error, Theorem~\ref{thm:lambda} gives a criterion that can be read independently of the arithmetic estimates.

\stage{Authorship.}
Jack Ryan directed and reviewed the research and takes full responsibility for the mathematics. AI tools assisted with proof discovery, adversarial checking, formalization, verification and exposition. The release \cite{Ry} records the scope and checks of the exact formalization. This manuscript has not been peer reviewed.

\parthead{I}{Exact rank of every non-stabilizer qubit vector}
\section{Preparing a table from copies of a state}\label{sec:stab}

\idea We want a state whose amplitude table has high price. We will show that no polynomial identity can distinguish the tables obtainable from our state from arbitrary tables. To do this, we first isolate one qubit with unequal amplitudes and then turn repeated uses of that qubit into a continuous family of diagonal maps.

\subsection{Stabilizer operations}

Write $V=\C^2$ and identify $V^{\otimes r}$ with functions on $\F_2^r$. For $v=(a,b)\in\F_2^{2r}$, let $P_v$ take $\ket x$ to $(-1)^{b\cdot x}\ket{x+a}$ times a fourth root of unity chosen to make $P_v$ Hermitian and $P_v^2=1$, with $P_0=1$. Their commutation signs are $(-1)^{[v,w]}$ for the symplectic form $[(a,b),(a',b')]=a\cdot b'+a'\cdot b$. A Clifford unitary permutes the Pauli lines $\C P_v$. A stabilizer vector is any scalar multiple of a Clifford image of $\ket{0^r}$, allowing zero. In particular $\chi(0)=0$.

Here are the elementary facts used below. We give the arguments to specify exactly what is allowed in a reduction.
\begin{description}
\item[(S1)] Tensor products, Clifford images, contractions with stabilizer vectors and Pauli eigenprojections preserve stabilizer vectors.
\item[(S2)] The amplitudes are precisely
\[
\sigma(x)=c[x\in A]\,i^{l(x)}(-1)^{q(x)},
\]
where $A$ is affine, $l$ is an integer linear combination of the bits and $q$ has degree at most two over $\F_2$.
\item[(S3)] A nonzero stabilizer vector is a joint eigenvector of the Paulis indexed by a Lagrangian $L$ (an $r$-dimensional subspace on which the symplectic form vanishes), and conversely. If $v\notin L$, both projections of the vector onto $P_v$ eigenspaces have norm $\|\sigma\|/\sqrt2$.
\end{description}

\emph{Justification.}
Single-qubit Cliffords turn every nonidentity factor of a Pauli into $Z$, and CNOTs and swaps concentrate their parity on one bit. Thus Cliffords act transitively on nonidentity Pauli lines. For a commuting independent family, after the first generator becomes $Z$ on one bit, the rest have only $I$ or $Z$ there. Multiply by the first to clear that bit and continue inductively. This proves the joint-eigenvector characterization, since a full family becomes the computational $Z$ operators and conjugation preserves the commutation signs. For $v\notin L=L^\perp$, some $P_u$ with $u\in L$ interchanges the two eigenspaces while preserving the state up to phase. This proves (S3). The projected state, if nonzero, has commuting labels $L$ when $v\in L$ and $(L\cap v^\perp)+\langle v\rangle$ otherwise. Tensor products concatenate commuting families. For contractions, undo the Clifford on the contracted register and project each bit to zero. After removing the fixed bits, the remaining commuting generators still give a full family by the same clearing argument. This proves (S1).

For (S2), project $L$ onto its translation coordinates to obtain a space $U$. Its pure $Z$ labels are exactly $U^\perp$ by commutation and dimension. Their eigenvalues confine the support to a coset of $U$, and the translations reach the entire coset. An invertible affine change of bits (implemented by CNOTs, swaps and $X$ gates) makes the support $\{(t,0)\}$. For each free bit $j$ a generator translates by $e_j$, with the eigenvalue absorbed into a multiplier $i^{a_j}(-1)^{b_j\cdot t}$. Starting at zero and setting the bits in order yields an integer linear phase and a quadratic sign. Substituting affine bits back preserves this form, since a parity modulo four is the sum of its bits minus twice their pairwise products modulo four. Conversely, prepare a uniform coset by Hadamards and an affine change, then apply phase gates $S=\mathrm{diag}(1,i)$, $Z$ and controlled-$Z$. This proves (S2).

The amplitude ratio of $\ket T$ is not a fourth root of unity. The full-support sign of $\ket{\mathrm{CCZ}}$ is $(-1)^{xyz}$, which cannot have form (S2). Indeed after dividing by its value at zero, a real sign forces every linear coefficient in $l$ to be even, and $xyz$ has degree three in the unique multilinear representation over $\F_2$.

A \emph{stabilizer operation} from $r$ to $r'$ qubits is a composition of tensor products with stabilizer vectors, Clifford operators, and contractions with stabilizer vectors. It is linear and maps stabilizer vectors to stabilizer vectors. Tensor powers of stabilizer operations are stabilizer operations.

Hence $\chi(Su)\le\chi(u)$. In particular, Pauli projection can be realized by changing basis, contracting one bit with a basis bra, appending that bit and undoing the change.

\subsection{Density and reduction}
The \emph{Zariski closure} of a set consists of all points satisfying every polynomial equation that holds on the set. A set is Zariski dense when its closure is the entire space. We use this only for exact rank.
Fix $\psi$. Let $\mathcal R_r\subseteq V^{\otimes r}$ be the set of all $S(\psi^{\otimes n})$, $n\ge0$, $S$ a stabilizer operation to $r$ systems, and $\mathcal W_r$ its Zariski closure. We view vectors as functions on $\F_2^r$. $\mathcal R_r$ contains the stabilizer vectors, is a cone, and is stable under the Clifford group.
If $f\in\mathcal R_r$ and $g\in\mathcal R_1$, then $f(x)g(x_1)$ belongs to $\mathcal R_r$. To obtain it, apply $\ket{x,y}\mapsto\ket{x,y-x_1}$ to $f\otimes g$ and contract with $\bra0$. The map is polynomial in each input. Holding first one input fixed and then the other extends the inclusion to both closures. For $r=1$ this says that $\mathcal W_1$ is closed under pointwise products.

\begin{lemma}[One useful basis]\label{lem:one}
For a single non-stabilizer qubit, $\mathcal R_1$ contains a vector $g$ with two nonzero coordinates of different moduli.
\end{lemma}
\begin{proof}
Normalize the vector. In each of the three Pauli eigenbases a zero coordinate would make the vector a stabilizer. If the coordinates had equal moduli in every basis, the expectations of $X,Y,Z$ would all vanish. Expanding the density matrix in the Pauli basis would give $I/2$, impossible for a pure state. All three basis changes are Clifford.
\end{proof}

\begin{lemma}[Density]\label{lem:dense}
For a single non-stabilizer qubit, $\mathcal W_r=V^{\otimes r}$ for every $r\ge1$.
\end{lemma}
\begin{proof}
Take $g$ from Lemma~\ref{lem:one} and put $z=g(1)/g(0)$. Multiplication by $z^{kx_1}$ preserves $\mathcal W_r$ for every positive integer $k$. For fixed $f\in\mathcal W_r$, each defining polynomial of $\mathcal W_r$ evaluated at $t^{x_1}f(x)$ is a polynomial in $t$ vanishing at the infinitely many distinct $z^k$. Hence multiplication by $t^{x_1}$ works for every complex $t$ (with $t^0=1$). By CNOTs and swaps the same holds with $x_1$ replaced by any nonzero parity $a\cdot x$ valued in $\{0,1\}$.

Start from the all-ones table. Given any nowhere-zero table, choose a complex logarithm of each entry separately. The resulting function is a linear combination of the constant and the parities, since the Fourier characters are $1-2(a\cdot x)$. Exponentiating expresses the table as a scalar times a product of the allowed factors. Finally every table is a limit of nowhere-zero ones and polynomial zero sets are Euclidean closed.
\end{proof}

\begin{lemma}[From many qubits to one {\cite[Appendix B]{Reichardt}}]\label{lem:reduce}
Let $f\in V^{\otimes m}$, $m\ge2$, be nonzero and not a stabilizer vector. Some stabilizer operation from $m$ to $m-1$ qubits maps $f$ to a vector that is nonzero and not a stabilizer vector.
\end{lemma}
\begin{proof}
We give an alternative proof using the Pauli eigenprojections of $f$.
It is enough to find $v\ne0$ and an eigenprojection $\Pi$ of $P_v$ such that $\Pi f$ is not a stabilizer vector. (A Clifford operator takes $P_v$ to $P_{(0,e_m)}$ up to a scalar, so it takes $\Pi f$ to a product $g\otimes\ket j$ with $j\in\{0,1\}$. Contract with $\bra j$. If $g$ were a stabilizer vector, so would be $\Pi f$.) Suppose that all these $\Pi f$ are stabilizer vectors.
Fix $v\ne0$, let $f_\lambda$ be the components of $f$ in the eigenspaces of $P_v$, and $L_\lambda\ni v$ the Lagrangian of $f_\lambda$ if $f_\lambda\ne0$. Let $\lambda$ be such that $\|f_\lambda\|$ is maximal.

Let $w\in L_\lambda\setminus\langle v\rangle$ and let $\Pi$ be the eigenprojection of $P_w$ with $\Pi f_\lambda=f_\lambda$. It commutes with $P_v$. The vector $g=\Pi f$ is a nonzero stabilizer vector with the components $\Pi f_\mu$ in the eigenspaces of $P_v$. If $g$ is not an eigenvector of $P_v$, then by (S3) both vectors $\Pi f_\mu$ have the norm of $\Pi f_\lambda=f_\lambda$,
so $\|f_\mu\|\ge\|\Pi f_\mu\|=\|f_\lambda\|\ge\|f_\mu\|$, $\Pi f_\mu=f_\mu$ for all $\mu$, and $f=\Pi f$ is a stabilizer vector, a contradiction. So $g=f_\lambda$ and $\Pi f_\mu=0$ for all $\mu\ne\lambda$.

Since $f$ is not a stabilizer vector, $f_\mu\ne0$ for some $\mu\ne\lambda$. For every $w\in L_\lambda\setminus\langle v\rangle$ we have seen that an eigenprojection of $P_w$ kills $f_\mu$. By (S3) $w\in L_\mu$, and the eigenvalues of $P_w$ on $f_\mu$ and $f_\lambda$ are different. These $w$ span $L_\lambda$, because $m\ge2$, so $L_\mu=L_\lambda=:L$.
The phases in the Pauli multiplication law cancel on taking ratios. Thus the quotient of the eigenvalues of $P_u$ on $f_\mu$ and on $f_\lambda$ is a character of $L\cong\F_2^m$. It is nontrivial at all $u\in L\setminus\langle v\rangle$, and at the nonzero multiples of $v$ because $\mu\ne\lambda$. But a character of $\F_2^m$, $m\ge2$, is trivial at some $u\ne0$.
\end{proof}

\section{A geometric separation on three edges}\label{sec:prices}

\idea A product of three shared indices copies the three edge addresses to their endpoints. A fourth party holding all three addresses could impose any table of amplitudes by a single contraction. If every table were cheap, that fourth party could be assigned distances too small to be compatible with the triangle.

A placed tensor has finitely many legs, each a based finite-dimensional space at a point of $\R^2$. Legs at one point may be grouped, and trivial legs may be inserted or removed. A \emph{tensor restriction} applies one linear map to each point. For a finite nonempty $S\subset\R^2$, $D_S(q)=\sum_{j\le q}\bigotimes_{x\in S}e_j$ is the shared label (a GHZ tensor, called a \emph{wire} if $|S|=2$). Put
\[
W(S)=\sqrt{2\pi}\,\mathbb E\max_{x\in S}\langle x,g\rangle,\qquad \soft_w(a_j)=w\ln\textstyle\sum_je^{a_j/w},
\]
where $g$ is a standard Gaussian vector. $W(S)$ is half the perimeter of the convex hull of $S$. For two points it is their distance. Let $o_1,o_2,o_3$ be the vertices of a unit equilateral triangle, $\Delta=\{o_1,o_2,o_3\}$, and $R$ its centroid. Then $W(\{o_i,o_j\})=1$, $W(\Delta)=W(\Delta\cup\{R\})=\frac32$, and $W(\{o_i,o_j,R\})=\frac12+\frac1{\sqrt3}$.

\stage{Tripartite lift.} Following \cite[Section~3]{Ry}, split $3B$ qubits into blocks $x,y,z$ of $B$ qubits each. For $X\colon\{0,1\}^B\times\{0,1\}^B\times\{0,1\}^B\to\C$ put
\[
\hat X=\sum_{x,y,z}X(x,y,z)\,e_{xy}\otimes e_{yz}\otimes e_{zx}\in(\C^{2^{2B}})^{\otimes3},
\]
with the three legs at $o_1,o_2,o_3$. The same definition works for arbitrary finite address sets. The lift is linear, $\widehat{X\otimes X'}=\hat X\otimes\hat X'$ (legs grouped at each point), and a function of two of the three blocks that multiplies $X$ acts on $\hat X$ by a diagonal map at one point.

\begin{lemma}\label{lem:lift}
The map $(x,y,z)\mapsto(xy,yz,zx)$ is injective. Hence $\hat X$ has the same multiset of nonzero entries as $X$. In particular $\|\hat X\|_F=\|X\|_2$.
\end{lemma}
\begin{proof}
The first leg index $xy$ determines $x$ and $y$, and the second, $yz$, determines $z$. So distinct $(x,y,z)$ give distinct basis tensors $e_{xy}\otimes e_{yz}\otimes e_{zx}$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (a) at (0,3.4641);
\coordinate (b) at (-2,0);
\coordinate (c) at (2,0);
\coordinate (r) at (0,1.1547);
\draw[ink!55,dashed] (a)--(r)--(b) (r)--(c);
\draw[sea,line width=1.4pt] (a)--(b)--(c)--cycle;
\foreach \v in {a,b,c} \fill[ink] (\v) circle (2.2pt);
\node[above,ink] at (a) {$o_1:(x,y)$};
\node[below left,ink] at (b) {$o_2:(y,z)$};
\node[below right,ink] at (c) {$o_3:(z,x)$};
\fill[rust] (-1,1.732) circle (2pt) node[left=3pt] {$m_{12}$};
\fill[rust] (1,1.732) circle (2pt) node[right=3pt] {$m_{13}$};
\fill[rust] (r) circle (2.2pt) node[below=3pt] {$R$};
\node[sea,left] at (-.49,2.75) {$y$};
\node[sea,right] at (.49,2.75) {$x$};
\node[sea,below] at (0,0) {$z$};
\draw[ink!25] (3.6,.1)--(3.6,3.45);
\node[anchor=west,align=left,text width=6.3cm] at (3.8,1.73) {
\textcolor{ink}{\textbf{Each edge carries $b$ bits.}}\\[4pt]
Each vertex sees $2b$ bits. The lift keeps the amplitude at $(xy,yz,zx)$.\\[8pt]
\textcolor{sea}{\textbf{Stabilizer ceiling}}\quad $3b\ln2$\\[5pt]
\textcolor{rust}{\textbf{Upper bound}}\quad $(\tfrac32+\sqrt3)b\ln2$\\[4pt]
The latter bound comes from copying each edge label to the centroid.};
\end{tikzpicture}
\caption{The unit triangle. The midpoints constrain extensions of the price. The centroid $R$ gives an explicit construction for the upper bound. The abstract extension may place its new party elsewhere.}
\label{fig:triangle}
\end{figure}

\subsection{What a price measures}

On a fixed finite set $I$ of parties, write $st$ for the tensor product grouped pointwise. Say $x$ is \emph{covered} by $t_1,\ldots,t_j$ if it is a sum of restrictions of them. A \emph{spectral point} in the cover convention is a nonnegative function $\varphi$ satisfying
\[
\varphi(1)=1,\qquad\varphi(st)=\varphi(s)\varphi(t),\qquad
\varphi(x)\le\sum_i\varphi(t_i)\quad\text{for every cover}.
\]
Allow the empty cover of zero. Replacing multiplicativity by submultiplicativity defines an \emph{upper functional}. A price is $H=s\ln\varphi$ for a scale $s>0$, with $H(0)=-\infty$. It is invariant under invertible local maps, including nonzero rescaling. Write
\[
\rho(A)=H(D_A(2))/\ln2,\qquad d(a,b)=\rho(\{a,b\}).
\]
Monotonicity and multiplicativity give $H(D_A(q))=\rho(A)\ln q$ by comparing $q^n$ to adjacent powers of two. For a common format on $A$,
\begin{equation}\label{eq:geosum}
H\Big(\sum_{j=1}^k t_j\Big)\le\max_j H(t_j)+\rho(A)\ln k .
\end{equation}

\emph{Why the coefficient is $\rho(A)$.}
For a direct sum on $A$, each party uses separate blocks for the terms. Set $g=\rho(A)/s$. In the $n$th power, all words of one multiplicity type $(n_j)$ give, up to local permutations, the direct sum of $M=\binom{n}{n_1,\ldots,n_k}$ copies of $\prod_j t_j^{n_j}$. Its $\varphi$-value is $M^g\prod_j\varphi(t_j)^{n_j}$. Each type is a restriction of the power, and the types cover it. There are at most $(n+1)^k$ types. For $g>0$, taking the $1/g$ power of the type values and summing gives $(\sum_j\varphi(t_j)^{1/g})^n$ by the multinomial theorem. Comparing maximum and sum and taking $n$th roots gives additivity of $\varphi^{1/g}$ on direct sums. For $g=0$ the same argument gives the maximum rule for $\varphi$. Ordinary addition is a restriction of direct sum. This proves \eqref{eq:geosum}, and on the full set with $g>0$ gives the usual normalized spectral point, with value $2$ on $D_I(2)$.

We use four facts from \cite{EG}, over the field $\C$.
\begin{itemize}
\item[(I1)] (Theorem 1.1.) Let $o_1,o_2,o_3$ be the vertices of an equilateral triangle of side $1$ in the plane and $m_{12}$ the midpoint of $o_1o_2$. There is a price on these four parties with $d$ equal to the Euclidean distance and $\rho(\{o_1,o_2,o_3\})=\frac32$.
\item[(I2)] (Proposition ``Copying a common label''.) For every price, $\rho(A\cup B)+\rho(A\cap B)\le\rho(A)+\rho(B)$ if $A\cap B\ne\emptyset$.
\item[(I3)] (Theorem 4.3, ``Curvature''.) Every spectral space embeds isometrically, with its prices, in a complete geodesic CAT(0) spectral space. For a pseudometric we first identify sites at distance zero.
\item[(I4)] (Lemma ``Closure''.) If $H\le B$ on a set of nonzero tensors of one format, then $H\le B$ at the nonzero points of its Zariski closure.
\end{itemize}
$d$ is a pseudometric, $\rho$ is monotone.

\subsection{Extending a price by one party}

\idea Give the new tensor $U$ a provisional cost and price everything else by the cheapest cover built from it and old tensors. The contraction hypothesis ensures that this cannot lower an old price. We then make the new prices multiplicative while preserving any finite list of old values, and use compactness to preserve them all.
\begin{lemma}[Extension]\label{lem:ext}
Let $\varphi$ be a spectral point on $I$, $r_\ast\notin I$, $U$ a tensor on $I\cup\{r_\ast\}$ and $c\ge1$ such that $\varphi(\ell(U^b))\le c^b$ for all $b\ge1$ and all linear functionals $\ell$ on the index of $U^b$ at $r_\ast$. Then there is a spectral point $\hat\varphi$ on $I\cup\{r_\ast\}$ that agrees with $\varphi$ on tensors on $I$ and has $\hat\varphi(U)\le c$.
\end{lemma}
\begin{proof}
All comparison constants $\kappa$ below are positive.

\emph{Step 1. Making an upper functional multiplicative.} Below every upper functional $p_0$ there is a spectral point $\varphi'$ such that $\varphi'(x)\le\kappa\,\varphi'(y)$ whenever $p_0(tx)\le\kappa\,p_0(ty)$ for all $t$. Consider the set of upper functionals $p'\le p_0$ obeying the following rule. If $p_0(tx)\le\kappa p_0(ty)$ for all $t$, then $p'(tx)\le\kappa p'(ty)$ for all $t$. Pointwise infima of chains stay in the set, since finitely many bounds can be approached simultaneously along a chain. Zorn's lemma gives a minimal $p'$.
$\lim_np'(t^n)^{1/n}$ is in the set, so $p'(t^n)=p'(t)^n$. For $a\ne0$ the function $\inf_np'(ta^n)/p'(a)^n$ is in the set, so it is $p'$, and $p'(ta)\ge p'(t)p'(a)$.

\emph{Why the two functions are in the set.} Write $P=p'$ and $F(t)=\lim_nP(t^n)^{1/n}$. The limit exists because $P$ is submultiplicative, and $F\le P\le p_0$, $F(1)=1$, $F(st)\le F(s)F(t)$.
Let $x$ be a sum of restrictions $r_1,\dots,r_j$ of $t_1,\dots,t_j$. Then $x^n$ is the sum of the $j^n$ products $r_{w_1}\cdots r_{w_n}$, and the product of the word $w$ is a restriction of $\prod_it_i^{n_i}$, where $n_i$ is the number of letters $i$ in $w$ (a change of the order of the factors is a relabelling of the indices at each party).
For $\epsilon>0$ there is $C_\epsilon$ with $P(t_i^k)\le C_\epsilon(F(t_i)+\epsilon)^k$ for all $i$ and all $k\ge0$. So
\[
P(x^n)\le\sum_{n_1+\dots+n_j=n}\binom n{n_1,\dots,n_j}\prod_iP(t_i^{n_i})\le C_\epsilon^{\,j}\Big(\sum_i\big(F(t_i)+\epsilon\big)\Big)^n ,
\]
and $F(x)\le\sum_iF(t_i)$. If $p_0(tx)\le\kappa p_0(ty)$ for all $t$, the property of $P$, used $n$ times with the tensors $t^nx^{n-1-k}y^k$, $0\le k<n$, in the place of $t$, gives $P(t^nx^n)\le\kappa^nP(t^ny^n)$, so $F(tx)\le\kappa F(ty)$. Hence $F$ is in the set, $F=P$ because $P$ is minimal, and $P(t^n)=P(t)^n$.
Now let $a\ne0$ and $Q(t)=\inf_nP(ta^n)/P(a)^n$. Here $P(a)\ge1$, because $1$ is a restriction of $a$. The quotients do not increase with $n$, so the infimum is a limit. $Q\le P$, and $Q(1)=1$ because $P(a^n)=P(a)^n$. A cover of $x$ by the $t_i$ gives a cover of $xa^n$ by the $t_ia^n$, so $Q(x)\le\sum_iQ(t_i)$. From $P(sta^{2n})\le P(sa^n)P(ta^n)$ we get $Q(st)\le Q(s)Q(t)$. The property of $P$ with $ta^n$ in the place of $t$ gives the property for $Q$. Hence $Q$ is in the set, and $Q=P$.

\emph{Step 2. Pricing covers.} Let $u(t)=\inf\sum_jc^{b_j}\varphi(B_j)$ over all covers of $t$ by tensors $U^{b_j}B_j$ with $B_j$ on $I$, $b_j\ge0$. Every tensor is covered at finite cost by simple tensors, each a restriction of $1$. Multiplication and composition of covers give submultiplicativity and the cover inequality, and $u(U)\le c$. For a tensor $A$ on $I$ we have $u(A)\le\varphi(A)$ by taking $b=0$. If $A=\sum_js_j$ with $s_j$ a restriction of $U^{b_j}B_j$, the map at $r_\ast$ is a functional $\ell_j$, because $A$ has a one-dimensional index at $r_\ast$. Thus $s_j$ is a restriction of $\ell_j(U^{b_j})B_j$ and $\varphi(A)\le\sum\varphi(s_j)\le\sum_jc^{b_j}\varphi(B_j)$. Hence $u=\varphi$ on tensors on $I$, including $1$, so $u$ is an upper functional.

\emph{Step 3. Preserving the old prices.} For a nonzero tensor $C$ on $I$ let $q_C(t)=\lim_nu(tC^n)/\varphi(C)^n$ (the quotient does not increase, because $u(C)=\varphi(C)$ by Step 2). It is an upper functional below $u$ (the argument for $Q$ in Step 1, with $u$ and $C$ in the place of $P$ and $a$, using $u(C^n)=\varphi(C)^n$) with $q_C(tC)=\varphi(C)q_C(t)$. Step 1 with $p_0=q_C$, $x=1$, $y=C$ and $\kappa=\varphi(C)^{-1}$ gives a spectral point $\varphi_C\le u$ with $\varphi_C(C)\ge\varphi(C)$. If $C=C_1\cdots C_k$, then $\varphi_C(C_i)\le u(C_i)=\varphi(C_i)$, so $\varphi_C(C_i)=\varphi(C_i)$ for all $i$. The spectral points below $u$ form a closed subset of the compact product $\prod_t[0,u(t)]$, using standard coordinate spaces for the formats. The closed conditions of matching individual old values have the finite intersection property just proved. Compactness gives a point matching them all.
\end{proof}

\subsection{Why the triangle forces an expensive table}

\idea For three unit edges, an extra cost of zero would put one new party at all three midpoints. To quantify this impossibility, sum its distances to the three vertices. A Euclidean equilateral triangle forces that sum to be at least $\sqrt3$, even in the larger space supplied by the extension.
Let $H$ be the price of (I1), and write $[q]=\{1,\ldots,q\}$.

\begin{proposition}[Quantitative price gap]\label{prop:gap}
Fix an integer $q\ge2$. With the pricing on the four sites of (I1),
\[
\sup_{b\ge1,\,T\ne0}\frac{H(\hat T)}{b\ln q}
 \ \ge\ 3+\frac{2\sqrt3-3}{4},
\]
where $T$ ranges over tables on $([q]^b)^3$. In particular some finite table has price greater than
$(3+\frac{23}{200})b\ln q$.
\end{proposition}
\begin{proof}
Suppose $H(\hat T)\le (3+E)b\ln q$ for all $b$ and $T$. Let
\[
U=D_{\{o_1,o_3,r_\ast\}}(q)D_{\{o_1,o_2,r_\ast\}}(q)D_{\{o_2,o_3,r_\ast\}}(q)
\]
with a new party $r_\ast$. The functionals $\ell$ on the index of $U^b$ at $r_\ast$ are the tables on $([q]^b)^3$, with $\ell(U^b)=\hat T$. Apply Lemma \ref{lem:ext} to $\varphi=e^{H/s}$ on the four old parties, where $s$ is the price scale and $c=q^{(3+E)/s}$ (the constant table gives $E\ge0$). Taking $s\ln\hat\varphi$ gives an extended price with
\[
\sum_{1\le i<j\le3}\rho(\{o_i,o_j,r_\ast\})\le3+E.
\]
Write $x_{ij}=\rho(\{o_i,o_j,r_\ast\})-1$ for each unordered pair. Monotonicity gives $x_{ij}\ge0$ and $\sum_{i<j}x_{ij}\le E$. Intersecting submodularity applied to the triples $\{o_i,o_j,r_\ast\}$ and $\{o_i,o_k,r_\ast\}$ gives
\[
\tfrac32+d(r_\ast,o_i)\le2+x_{ij}+x_{ik}.
\]
Summing over the vertices yields $\sum_i d(r_\ast,o_i)\le\tfrac32+2E$.

In the complete CAT(0) space of (I3), the old $m_{12}$ is the midpoint of $o_1o_2$, and its distance to $o_3$ is $\sqrt3/2$, equal to the comparison distance.
The flat triangle lemma \cite[Proposition 2.8]{Bridson} therefore identifies the convex hull of $o_1,o_2,o_3$ with a Euclidean equilateral triangle. Nearest-point projection onto that hull does not increase the distance from $r_\ast$ to each vertex \cite[Proposition 2.6(1)]{Bridson}. In the Euclidean triangle, the sum of distances to the vertices is convex and invariant under $120^\circ$ rotation about the center. Averaging the three rotations shows that the sum is minimized at the center, where it is $\sqrt3$. Consequently
\[
\sqrt3\le \sum_i d(r_\ast,o_i)\le\tfrac32+2E.
\]
Every uniform upper bound must have $E\ge (2\sqrt3-3)/4>23/200$.
\end{proof}

\subsection{Why the lift of a stabilizer is cheap}

\idea After removing the phases, split off the directions in the support visible to just two parties. Every remaining coordinate can be read at all three parties. Counting how much each vertex can store gives the bound in Figure~\ref{fig:triangle}.

\begin{lemma}[Stabilizer vectors are cheap]\label{lem:cheap}
Let $\sigma$ be a nonzero stabilizer vector on $N$ systems, and let the coordinates be divided into three blocks $x\in X$, $y\in Y$, $z\in Z$, where $X,Y,Z$ are spaces over $\F_2$ of total dimension $N$. Then $H(\hat\sigma)\le N\ln 2$.
\end{lemma}
\begin{proof}
By (S2) $\sigma=c\,[(x,y,z)\in A]$ times a product of nowhere vanishing functions of at most two coordinates. Every such function depends on at most two of the blocks, so it acts by an invertible diagonal map at one party and does not change the price. A translation of $A$ acts by permutations of the bases at the parties. So let $\sigma=[(x,y,z)\in W]$ with a linear subspace $W\subseteq X\oplus Y\oplus Z$.
Put $K_1=W\cap Z$, $K_2=W\cap X$, $K_3=W\cap Y$ and $W=K_1\oplus K_2\oplus K_3\oplus M$, with dimensions $k_1,k_2,k_3,m$. Party $o_1$ holds $(x,y)$, which is an injective function on $W/K_1\cong K_2\oplus K_3\oplus M$. In the same way $o_2$ holds $(y,z)$, injective on $W/K_2$, and $o_3$ holds $(z,x)$, injective on $W/K_3$.
So after injective relabelling of the bases $\hat\sigma$ is the product of a wire between $o_2,o_3$ for $K_1$, a wire between $o_1,o_3$ for $K_2$, a wire between $o_1,o_2$ for $K_3$, and a label on all three parties for $M$. Its price is $(k_1+k_2+k_3+\frac32m)\ln 2$. Counting dimensions, $k_2+k_3+m\le\dim X+\dim Y$, $k_1+k_3+m\le\dim Y+\dim Z$, $k_1+k_2+m\le\dim Z+\dim X$. The sum of the three is
$2(k_1+k_2+k_3)+3m\le2N$.
\end{proof}

\section{From the geometric gap to exact rank}
\idea A subexponential decomposition of tensor powers would put every reachable table below the ceiling. The closure rule would then impose that ceiling on every table. The expensive table in Proposition~\ref{prop:gap} rules this out.

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
The stabilizer case follows from (S1).
Now suppose $\psi$ is a non-stabilizer vector. If $m\ge2$, Lemma \ref{lem:reduce}, used $m-1$ times, gives a stabilizer operation $S$ such that $\psi'=S\psi\in V$ is nonzero and not a stabilizer vector, and $\chi(\psi'^{\otimes n})\le\chi(\psi^{\otimes n})$. So let $m=1$. By submultiplicativity of $\chi$ and Fekete's lemma, $c=\lim_n\frac1n\log_2\chi(\psi^{\otimes n})$ exists and $\chi(\psi^{\otimes n})\ge2^{cn}$ for all $n$. Suppose $c=0$.

Let $b\ge1$ and $\Phi\in\mathcal R_{3b}$, $\Phi=S(\psi^{\otimes n})\ne0$. Then $\Phi^{\otimes N}=S^{\otimes N}(\psi^{\otimes nN})$ is a sum of $\chi(\psi^{\otimes nN})=2^{o(N)}$ stabilizer vectors on $3bN$ systems. Divide the coordinates of each copy into three blocks of $b$. By Lemma \ref{lem:cheap} and \eqref{eq:geosum}
\[
N\,H(\hat\Phi)=H\big(\widehat{\Phi^{\otimes N}}\big)\le3bN\ln2+\tfrac32\,o(N)\ln2,
\]
so $H(\hat\Phi)\le3b\ln2$. By Lemma~\ref{lem:dense} the nonzero reachable tables are Zariski dense (their closure contains zero by scaling). The lift is linear, hence Zariski continuous. By (I4) the bound extends to every nonzero table, contradicting Proposition~\ref{prop:gap} for $q=2$.
\end{proof}

\subsection{An exponent in terms of the T-state witness size}\label{sec:tquant}
Take a complex-valued witness table on binary strings from Proposition \ref{prop:gap}, with block size $b$. Put
$w=3b$, $D=2^w$, $L=w+11$, $M=2^L$ and $h=bM$. Regard each input to $T^{\otimes M}$ as a list of $M$ words of $w$ bits.
The value of $T^{\otimes M}$ is constant on each class of lists with the same word multiplicities. There are at most
$(M+1)^D$ such classes. Expand $T^{\otimes M}$ as a sum of the indicators of the classes with nonzero values,
each multiplied by that value. A nonzero scalar leaves the price unchanged. The sum inequality on the three occupied sites adds at most
\[
\tfrac32 D\ln(M+1)\le\tfrac{45}{2}bD\ln2<\tfrac{3}{200}h\ln2,
\]
using $L+1\le15b$ and $M=2048D$. By multiplicativity the lifted power costs more than $(3+\frac{23}{200})h\ln2$. Thus some class indicator $S$ on three $h$-bit blocks has $H(\hat S)>(3+\frac1{10})h\ln2$.

To compute $S$, sort the list of $M$ words and compare it with the fixed sorted list for that class. Batcher's bitonic sorting network \cite{Batcher} sorts the two halves in parallel and merges $2^j$ words in $j$ layers at level $j$. Its $1+\cdots+L$ layers each have $M/2$ comparisons, giving $Q=ML(L+1)/4$ compare-and-exchange operations.
Each uses at most $2w$ Boolean AND gates, with XOR and NOT free for this count. To compare, process bits from least to most significant. Given the comparison bit $c$ for the lower bits, the bit after reading $a_i,b_i$ is $c\oplus((a_i\oplus b_i)\land(a_i\oplus c))$.
To swap conditionally, XOR each bit of both words with the comparison bit AND the difference of the two bits. Comparing the sorted list with the fixed list uses at most $wM$ further AND gates.

Evaluate the circuit reversibly on $wM$ plus states, storing each gate output in a fresh ancilla. Use a Toffoli for each AND, copy the decision bit, and reverse the circuit to reset the workspace. Postselect the copied bit to be one. To implement a Toffoli with seven $T$ or $T^\dagger$ gates, conjugate a CCZ by Hadamards on the target and use the identity
\[
4xyz=x+y+z-(x\oplus y)-(x\oplus z)-(y\oplus z)+(x\oplus y\oplus z)
\]
on bits. Each parity is computed and uncomputed by CNOT gates. A $T$ gate is realized by a CNOT from the data bit to a copy of $\ket T$ followed by postselection of that copy onto zero. A Clifford phase correction changes this to $T^\dagger$. Thus a stabilizer operation on $k\le14w(2Q+M)=42h(1+L(L+1)/2)$ copies of $\ket T$ produces $S$ up to a nonzero scalar.

The gap and the sum inequality give $\chi(\ket T^{\otimes k n})\ge 2^{hn/15}$ for all $n\ge1$.
Tensoring a decomposition of $\ket T^{\otimes n}$ $k$ times gives
$\chi(\ket T^{\otimes k n})\le \chi(\ket T^{\otimes n})^k$. In particular one may take
$c=[630(1+L(L+1)/2)]^{-1}$ in the exponential bound, where $L=3b+11$.
This argument for $\ket T$ uses the price gap and exact Boolean preparation.

The block size $b$ is existential. The formula does not supply a numerical exponent without a certified witness size.

\parthead{II}{Approximation at vanishing error}
\section{What exact rank alone guarantees}

\begin{definition}\label{def:chi}
For a unit vector $\psi\in(\C^2)^{\otimes r}$ and $\delta\in(0,1)$ put
\[
\chi_\delta(\psi)=\min\{\chi(u):\|u-\psi\|_2\le\delta\},\qquad
\chi^\circ_\delta(\psi)=\min\{\chi(u):\|u\|_2=1,\ \|u-\psi\|_2\le\delta\}.
\]
\end{definition}

\begin{lemma}\label{lem:conv}
For $0<\delta<1/2$, $\chi^\circ_{2\delta}(\psi)\le\chi_\delta(\psi)\le\chi^\circ_\delta(\psi)$. Moreover $\chi_\delta(\psi)\ge1$, and $\chi_\delta$ is unchanged if $\psi$ is multiplied by a phase.
\end{lemma}
\begin{proof}
The right inequality holds because the second minimum is over a smaller set. If $\|u-\psi\|\le\delta<1$, then $u\ne0$. Put $\tilde u=u/\|u\|$. Then $\chi(\tilde u)=\chi(u)$ and $\|\tilde u-\psi\|\le\big|1-\|u\|\big|+\|u-\psi\|\le2\delta$. Phases are absorbed into the coefficients of a stabilizer decomposition.
\end{proof}

For unit vectors, $\min_\theta\|\tilde u-e^{i\theta}\psi\|^2=2-2|\langle\psi,\tilde u\rangle|$. So the fidelity convention $|\langle\psi,\tilde u\rangle|^2\ge1-\epsilon$ corresponds to $\delta=\Theta(\sqrt\epsilon)$. For Theorem~\ref{thm:main} the normalization factor can be absorbed into $\gamma_0$, and using infidelity as the error parameter doubles $a$.

\subsection{The difficulty with a fixed span}

\idea In a fixed span the best approximation is an orthogonal projection. If $A$ has independent normalized stabilizer columns, the best-fit coefficients are $(A^\dagger A)^{-1}A^\dagger\psi$. The worst coefficient-vector norm over unit targets is $\lambda_{\min}(A^\dagger A)^{-1/2}$ by singular value decomposition. For example, if the inverse Gram matrix has operator norm $2.5^k$, the worst coefficient norm is $2.5^{k/2}$. We need no particular asymptotic base.

Here is an exact example of exponential cancellation. For $m\ge3$ take the standard basis words $u_1,\ldots,u_m$ of $\F_2^m$. The words $v_j=u_j+u_{j-1}+u_{j-2}$, $3\le j\le m$, are distinct and disjoint from them. Take the $2m-2$ normalized columns
\[
\ket{u_1},\ \ket{u_2},\quad
\ket{v_j},\quad
s_j=\tfrac12(\ket{u_j}-\ket{u_{j-1}}-\ket{u_{j-2}}+\ket{v_j})
\quad(3\le j\le m).
\]
Each $s_j$ is a stabilizer state, since its support is an affine plane with a linear sign in the two free bits. The columns are independent by triangularity on the $u_j$ coordinates followed by the $v_j$ coordinates. In this basis, expanding
$\ket{u_j}=2s_j+\ket{u_{j-1}}+\ket{u_{j-2}}-\ket{v_j}$
shows that the coefficient of $\ket{u_2}$ in $\ket{u_m}$ is the Fibonacci number $F_{m-1}$, with $F_1=F_2=1$. The target itself has rank one. This illustrates the danger of using a particular basis to estimate the cost of the best expansion.

\subsection{A quantitative benchmark for the T state}

The next estimate avoids a choice of coefficients. It uses the ratio of two Gram determinants to measure the squared distance to a span. Write $\zeta_8=e^{i\pi/4}$. The four embeddings of $\Q(\zeta_8)$ send $\zeta_8$ to its four odd powers. We group them in conjugate pairs denoted $v_1$ and $v_3$.

\begin{proposition}\label{prop:doubly}
Suppose $\chi(\ket T^{\otimes n})\ge2^{c_0n}$ for all $n$ as in Theorem~\ref{thm:exact}. If $\delta<2^{-n\lceil2^{c_0n}\rceil}$, in particular if $\delta<2^{-n2^n}$, then $\chi_\delta(\ket T^{\otimes n})\ge2^{c_0n}$.
\end{proposition}
\begin{proof}
Let $u=\sum_{j\le k}c_j\sigma_j$ with $k<2^{c_0n}$ and let $V$ be the span of the $\sigma_j$. Then $\psi=\ket T^{\otimes n}\notin V$ and $\|u-\psi\|\ge\operatorname{dist}(\psi,V)$. By (S2) $V$ has a basis $\sigma'_1,\dots,\sigma'_r$ ($r\le k$) with entries in $\{0,\pm1,\pm i\}$. Put $\psi'=2^{n/2}\psi$, whose entries are $\zeta_8^{|x|}$. Let $G$ and $G'$ be the Gram matrices of $(\sigma'_1,\dots,\sigma'_r)$ and $(\sigma'_1,\dots,\sigma'_r,\psi')$. They have entries in $\Z[\zeta_8]$ and real positive determinants under every embedding. Indeed embeddings commute with complex conjugation, and linear independence is preserved because a nonzero minor stays nonzero. By Hadamard's inequality each conjugate of $\det G'$ is at most $(2^n)^{r+1}$ and each conjugate of $\det G$ is at most $2^{nr}$. The conjugates of $\det G'$ come in complex-conjugate pairs with equal values $d_1$ (at $v_1$) and $d_3$, and their product $(d_1d_3)^2$ is a positive integer because $\det G^\prime$ is a nonzero algebraic integer. So $d_1\ge d_3^{-1}\ge2^{-n(r+1)}$ and projecting the last column orthogonally off the preceding ones gives
\[
\operatorname{dist}(\psi,V)^2=2^{-n}\,\frac{\det G'}{\det G}\ge2^{-n}\cdot\frac{2^{-n(r+1)}}{2^{nr}}=2^{-2n(r+1)}.
\]
Since $k$ is an integer strictly below $2^{c_0n}$, we have $k+1\le\lceil2^{c_0n}\rceil$, and hence $\|u-\psi\|\ge2^{-n(k+1)}\ge2^{-n\lceil2^{c_0n}\rceil}>\delta$. Finally, $\chi(\ket T^{\otimes n})\le2^n$ gives $c_0\le1$ and $\lceil2^{c_0n}\rceil\le2^n$.
\end{proof}

\section{A price that sees the norm}\label{sec:prelim}

\idea A geometric price is unchanged if all amplitudes shrink by a million. We need a second quantity that registers this shrinkage while retaining enough of the original price on one chosen table. Adelic comparison supplies a family of such quantities. Its guarantee averages over different ways of measuring the same algebraic entries.

\subsection{Reading the arithmetic in circuit terms}

A \emph{place} specifies how to measure the size of a number. At an archimedean place we substitute complex numbers for the algebraic symbols and take the usual modulus. A finite place measures divisibility by a prime. For example, at the place above $2$, dividing by $2$ doubles the size. The word \emph{adelic} means that these measurements are considered together.

Let $K=\Q(\zeta_8)$, $\zeta_8=e^{i\pi/4}$, so $[K:\Q]=4$ and $\Z[\zeta_8]$ is its ring of integers. $K$ is totally imaginary. Its two archimedean places are $v_1$, given by the embedding $\iota_1\colon\zeta_8\mapsto e^{i\pi/4}$, and $v_3$, given by $\zeta_8\mapsto e^{3i\pi/4}$. Both have weight $n_{v_1}=n_{v_3}=[\C:\R]/4=\frac12$. The prime $2$ is totally ramified, so there is exactly one dyadic place $\pp=(1-\zeta_8)$, with $n_\pp=[K_\pp:\Q_2]/4=1$. As in \cite{AC}, $|\cdot|_v$ extends the usual absolute value of $\Q_{v_0}$ at the place $v_0$ below $v$. We use the ordinary complex modulus and $|\sqrt2|_\pp=2^{-1/2}$. We use $v_1$ to identify $K$-tensors with complex tensors, so that $K$-tensors evaluated at $v_1$ are the physical vectors. $F_v(T)$ is the Euclidean (Frobenius, not squared) norm of the entries at an archimedean place and their maximum norm at a finite place. The height of a nonzero $T$ over $K$ is $h(T)=\sum_vn_v\ln F_v(T)$. By the product formula $\sum_vn_v\ln|\alpha|_v=0$ for $\alpha\in K^\times$, $h$ is invariant under nonzero scalars.

For example, for a rational unit vector $w/2^d$ with $w$ integral and at least one odd entry, both complex norms are one. No odd prime contributes, since $\sum_i w_i^2=2^{2d}$, and the dyadic maximum is $2^d$. Thus the height is exactly $d\ln2$. An integral table over $\Z[\zeta_8]$ has no positive finite-place contributions. The lift preserves $F_v$ at every place by Lemma~\ref{lem:lift}, hence preserves the height.

\subsection{The input from adelic comparison}
From now on $H$ denotes the geometric functional on $K$ supplied below. We do not identify it with the particular complex price in Part~I. For $w>0$, $\soft_w$ lies between the maximum and the maximum plus $w$ times the logarithm of the number of terms. Put $\soft_0=\max$ by continuity.

\begin{hypA}[Theorem~A.1 and Section~A9 of \cite{AC}, as used here]
There is a functional $H$ on placed tensors over $K$, finite away from zero with $H(0)=-\infty$, and for each $\lambda>0$ there is a Radon probability law $\mu_\lambda$ on functionals $P$ on placed complex tensors at $v_1$, with corresponding laws at the other places. We use the topology of pointwise convergence. Local functionals take value $-\infty$ at zero and finite values elsewhere. The following rules hold.
\begin{enumerate}
\item[(A0)] \cite[A.1(1)]{AC} $H$ is invariant under nonzero scalars, additive on tensor products, and nonincreasing under tensor restrictions over $K$. It combines direct sums on nonempty $S$ by $\soft_{W(S)}$. In particular $H(D_S(q))=W(S)\ln q$ for every finite nonempty $S$ and $q\ge1$.
\item[(A1)] \cite[A.1(2)]{AC} Every $P$ in the support of $\mu_\lambda$ is additive on tensor products.
\item[(A2)] \cite[A.1(3)]{AC} For every nonzero $T$ over $K$ and every $P$ in the support, $P(T)\le H(T)+\lambda\ln F_{v_1}(T)$. The analogous bound holds at every place $v$ for the law at $v$, and the product inequality $\sum_vn_v\big(\mathbb EP_v(T)-H(T)\big)\ge0$ holds.
\item[(A3)] \cite[\S A9]{AC} For every $P$ in the support, every finite set $S'\subset\R^2$ of $s=|S'|$ points, and all complex tensors $T_i$ on $S'$ of one format,
\[
P\Big(\sum_iT_i\Big)\le\soft_{w''}\big(P(T_i)\big),\qquad w''=W(S')+\tfrac\lambda2+\tfrac{s\lambda}2 .
\]
Moreover $e^{P/w''}$ is continuous on each format, and $P(T)=\lim_mP(T_m)$ whenever $T_m\to T$ with $T_m$ over $K$.
\end{enumerate}
\end{hypA}

Here $P=P_{v_1,\lambda}$, with the parameter suppressed. The individual rules hold throughout the support \cite[after Theorem~A.1]{AC}. Only the product inequality in (A2) is an expectation. Since every gap $H(T)+\lambda\ln F_v(T)-P_v(T)$ is nonnegative, subtracting the product inequality from $\lambda h(T)$ gives the \emph{gap bound} \cite[p.~7]{AC}
\begin{equation}\label{eq:gap}
\sum_vn_v\,\mathbb E\big[H(T)+\lambda\ln F_v(T)-P_v(T)\big]\le\lambda\,h(T)\qquad(T\ne0\text{ over }K).
\end{equation}
On the triangle $\Delta$ ($s=3$, $W=\frac32$), (A3) gives $w''=\frac32+2\lambda$ and, for two summands,
\begin{equation}\label{eq:sum}
P(T_1+T_2)\le\max\big(P(T_1),P(T_2)\big)+\big(\tfrac32+2\lambda\big)\ln2 .
\end{equation}
For the finite-set construction on $S$ put $w=W(S)+\lambda$. The continuity in (A3) follows from the uniform H\"older bound $|e^{P(T)/w}-e^{P(T')/w}|\le e^{P(T-T')/w}\le C\,F_{v_1}(T-T')^{\lambda/w}$ of \cite[Section~A9]{AC}, extended from $K$ to $K_{v_1}=\C$. Since $\iota_1(K)\supseteq\Q(i)$ is dense in $\C$, every complex tensor is a limit of $K$-tensors.

\subsection{Four bounds for the geometric price}
\idea The first two bounds transfer Part~I to the arithmetic field. The other two control arbitrary errors and the support of a witness. To bound any table, copy its three edge addresses to the centroid and apply the table there.

\begin{lemma}\label{lem:Hbounds}
Assume (A0). Let $X$ be a nonzero table on $3B$ qubits, split into three blocks of $B$, with entries in $K$.
\begin{enumerate}
\item[(a)] \emph{(Stabilizer lifts are cheap.)} If $X$ is a stabilizer vector, $H(\hat X)\le 3B\ln 2$.
\item[(b)] \emph{(Sum rule.)} For nonzero tensors $X_1,\dots,X_k$ over $K$ on $\Delta$ of one format with $\sum_jX_j\ne0$, $H(\sum_jX_j)\le\max_jH(X_j)+\frac32\ln k$.
\item[(c)] \emph{(Centroid bound.)} $H(\hat X)\le(\frac32+\sqrt3)B\ln2=(3B+\etam(B))\ln 2$, where $\etam(B)=(\sqrt3-\frac32)B\approx0.232\,B$.
\item[(d)] \emph{(Support bound.)} $H(\hat X)\le\frac32\ln|\supp X|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(\textit{a}) This follows as in Lemma~\ref{lem:cheap}, using only maps over $K$. By (S2), $X=c\,[x\in A]$ times nowhere-vanishing functions with values in $\{\pm1,\pm i\}\subset K$, each depending on at most two coordinates and hence on at most two blocks. Each such function acts by an invertible diagonal map at one point, and translating $A$ permutes bases. Hence one may take $X=[(x,y,z)\in W']$ for a linear subspace $W'$. Let $\mathcal X,\mathcal Y,\mathcal Z\cong\F_2^B$ be the three block subspaces. Writing $W'=K_1\oplus K_2\oplus K_3\oplus M$ with $K_1=W'\cap\mathcal Z$, $K_2=W'\cap\mathcal X$, $K_3=W'\cap\mathcal Y$, injective relabellings turn $\hat X$ into a product of three wires of dimensions $2^{k_i}$ and the label $D_\Delta(2^m)$, of value $(k_1+k_2+k_3+\frac32m)\ln2$ by (A0). Counting dimensions at the three points gives $2(k_1+k_2+k_3)+3m\le 6B$.

\noindent(\textit{b}) The sum is a restriction of the direct sum on $\Delta$ (add the blocks at each point), and $\soft_{3/2}(a_j)\le\max_ja_j+\frac32\ln k$.

\noindent(\textit{c}) Let $q=2^B$ and $U=D_{\{o_1,o_3,R\}}(q)\otimes D_{\{o_1,o_2,R\}}(q)\otimes D_{\{o_2,o_3,R\}}(q)$, with the labels carrying $x$, $y$, $z$ respectively. Contracting the leg at $R$ with the functional $X$ on $(\{0,1\}^B)^3$ gives $\hat X$. This is a tensor restriction followed by removal of a trivial leg, so $H(\hat X)\le H(U)=3(\frac12+\frac1{\sqrt3})\ln q$.

\noindent(\textit{d}) To obtain $\hat X$ from $D_\Delta(|\supp X|)$, send the $j$-th unit, indexed by $(x,y,z)\in\supp X$, to $X(x,y,z)e_{xy}$, $e_{yz}$ and $e_{zx}$ at the three points.
\end{proof}

In Section~\ref{sec:barriers} we need a complex version of $H$.

\begin{lemma}[Complex extension]\label{lem:HC}
Assume (A0), and let $S_4=\Delta\cup\{R\}$. There is a function $H_\C$ on complex tensors on $S_4$ that agrees with $H$ on $K$-tensors, is invariant under nonzero scalars, additive on products, nonincreasing under complex tensor restrictions, nonnegative on nonzero tensors, and satisfies $H_\C(\sum_{j\le k}X_j)\le\max_jH_\C(X_j)+\frac32\ln k$. Lemma~\ref{lem:Hbounds}(a)--(d) hold for $H_\C$ and complex tables $X$.
\end{lemma}
\begin{proof}
By (A0) and $W(S_4)=\frac32$, $\varphi=e^{2H/3}$ on $K$-tensors on $S_4$ is a spectral point in the sense of \cite[Section~3.1]{ATG}, that is, a restriction-monotone semiring homomorphism. Indeed it is multiplicative, monotone under restriction, satisfies $\varphi(1)=1$ and $\varphi(0)=0$, and is additive on direct sums on $S_4$ because (A0) combines them by exactly $\soft_{3/2}$. It is also subadditive under covers, because a sum of restrictions is a restriction of a direct sum on $S_4$. By \cite[Proposition~3.1]{ATG} (``under any field extension the possible joint evaluations on tensors defined over the ground field stay the same'') there is a spectral point $\varphi_\C$ on complex tensors on $S_4$ with the same values on $K$-tensors. Put $H_\C=\frac32\ln\varphi_\C$. The listed properties follow from the spectral-point axioms. Labels are rational, so $H_\C(D_I(q))=W(I)\ln q$ for $I\subseteq S_4$. The proofs of Lemma~\ref{lem:Hbounds} use nothing else.
\end{proof}

\section{An exactly preparable witness}\label{sec:witness}

\idea Part~I used the Zariski closure of low-price sets. Hypothesis~A gives no such rule for $H$. Instead we force an expensive table over the rationals themselves, clear denominators and pad a tensor power to unit norm. The resulting amplitudes can be prepared exactly by either of the two gate sets we need.

\subsection{Expensive tables over subfields}

\begin{proposition}\label{prop:expensive}
Assume (A0) and let $F\subseteq K$ be a subfield. There are $b\ge1$ and a nonzero $T\colon(\{0,1\}^b)^3\to F$ with $H(\hat T)>3b\ln2$. After scaling, $T$ may be taken with values in the ring of integers of $F$, so in $\Z$ for $F=\Q$ and in $\Z[\zeta_8]$ for $F=K$.
\end{proposition}
\begin{proof}
Let $I_5=\{o_1,o_2,o_3,m_{12},m_{13}\}$, where $m_{1j}$ is the midpoint of $o_1o_j$. Then $W(I_5)=\frac32$. For tensors over $F$ on $I_5$ put $\varphi=e^{2H/3}$. It is a spectral point over $F$ in the cover convention of Part~I. By (A0), $\varphi(1)=1$ and $\varphi$ is multiplicative. If $X=\sum_jr_j$ with $r_j$ an $F$-restriction of $t_j$, then $X$ is a $K$-restriction of the direct sum of the $t_j$ on $I_5$, so $H(X)\le\soft_{3/2}(H(t_j))$, that is, $\varphi(X)\le\sum_j\varphi(t_j)$. In particular, the normalized label values $\rho(A)$ of Section~\ref{sec:prices} equal $W(A)$.

Suppose $H(\hat T)\le3b\ln2$ for all $b$ and all $T$ over $F$. With a new party $r_\ast$ put
\[
U=D_{\{o_1,o_3,r_\ast\}}(2)D_{\{o_1,o_2,r_\ast\}}(2)D_{\{o_2,o_3,r_\ast\}}(2).
\]
Contractions at $r_\ast$ of $U^{\otimes b}$ give exactly the lifted tables over $F$, so their $\varphi$-values are at most $4^b$. Lemma~\ref{lem:ext}, which used only covers over the given field, gives an extension $\hat\varphi$ with $\hat\varphi(U)\le4$. For $J=I_5\cup\{r_\ast\}$ let $g_0=\ln\hat\varphi(D_J(2))/\ln2\ge2/3$, using any old unit edge. The type argument for \eqref{eq:geosum} makes $\hat\varphi^{1/g_0}$ a normalized spectral point. By scalar extension \cite[Proposition~3.1]{ATG}, it agrees on $F$-tensors with some complex spectral point $\psi_\C$ on $J$. The complex price $H'=\tfrac32g_0\ln\psi_\C$ preserves all the label values of $\tfrac32\ln\hat\varphi$, since labels are rational.

Thus $d$ is Euclidean on $I_5$, $\rho(\Delta)=3/2$ and $\sum_{i<j}\rho(\{o_i,o_j,r_\ast\})\le3$. Each term is at least one. As in Proposition~\ref{prop:gap}, (I2) gives $d(o_i,r_\ast)\le1/2$ at all three vertices. In the space of (I3), after identifying points at zero distance, $r_\ast$ must be both $m_{12}$ and $m_{13}$ by uniqueness of midpoints. But these two points are distance $1/2$ apart. Finally clear denominators by a nonzero integer, which leaves $H$ unchanged.
\end{proof}

\subsection{Lossless padding}

\idea Dividing by the norm of a table can introduce an unavailable square root. We instead choose a power of two for the desired squared norm and fill the deficit with four integer squares, or eight squared moduli in the cyclotomic case. Projecting away the extra coordinates recovers the entire original power up to scale, so its price survives.

\begin{proposition}\label{prop:pad}
Assume (A0). Let $T\colon(\{0,1\}^b)^3\to\Z[\zeta_8]$ be nonzero with $H(\hat T)=(3b+\eta_0)\ln2$, $\eta_0>0$, and let $M>6/\eta_0$ be an integer. Put $b'=Mb+2$. There are $t\ge0$ and $\Phi\in(\C^2)^{\otimes3b'}$ with entries in $\Z[i,1/\sqrt2]$ such that $\|\iota(\Phi)\|_2=1$ under both archimedean embeddings and
\[
H(\hat\Phi)\ge M(3b+\eta_0)\ln2=(3b'+\eta)\ln2,\qquad \eta:=M\eta_0-6>0 .
\]
If $T$ is integer-valued, the same holds with $b'=Mb+1$ for any integer $M>3/\eta_0$, $\eta:=M\eta_0-3$, $t$ even, and $\Phi=2^{-t/2}w$ with $w\in\Z^{2^{3b'}}$, so that $\Phi$ has entries in $\Z[\frac12]$.
\end{proposition}
\begin{proof}
\emph{The norm.} Complex conjugation on $K$ is $\zeta_8\mapsto\zeta_8^{-1}$. It commutes with every embedding because $\mathrm{Gal}(K/\Q)$ is abelian. So $s:=\|T\|_2^{2M}=(\sum_xT(x)\overline{T(x)})^M$ lies in $K\cap\R\cap\Z[\zeta_8]=\Z[\sqrt2]$, where $\sqrt2=\zeta_8+\zeta_8^{-1}$. The two embeddings of $\Q(\sqrt2)$ send $s$ to $\|\iota(T)\|^{2M}>0$, so $s=u+v\sqrt2$ with $u,v\in\Z$ and $u>|v|\sqrt2$. In $\Z[\zeta_8]$,
\[
|1-\zeta_8|^2=2-(\zeta_8+\zeta_8^{-1})=2-\sqrt2,\qquad |1+\zeta_8|^2=2+\sqrt2 .
\]
Choose $t$ with $2^t\ge u+2|v|$. If $v\ge0$, then $2^t-s=(2^t-u-2v)+v(2-\sqrt2)=A+v\,|1-\zeta_8|^2$. If $v<0$, then $2^t-s=(2^t-u+2v)+(-v)(2+\sqrt2)=A+|v|\,|1+\zeta_8|^2$. In both cases $A\in\Z_{\ge0}$. By Lagrange's four-square theorem $A=\sum_{r\le4}a_r^2$ and $|v|=\sum_{r\le4}c_r^2$ with $a_r,c_r\in\Z$. Hence
\begin{equation}\label{eq:eight}
2^t-s=\sum_{r=1}^8|z_r|^2,\qquad z_r=a_r\ (r\le4),\quad z_{4+r}=c_r(1\mp\zeta_8)\ (r\le4),
\end{equation}
an identity in $\Z[\zeta_8]$ with $z_r\in\Z[\zeta_8]$.

\emph{The padded vector.} Write the blocks of the $3b'$ qubits as $x'=(x,\alpha)$, $y'=(y,\beta)$, $z'=(z,\gamma)$, with $x,y,z\in\{0,1\}^{Mb}$ and $\alpha,\beta,\gamma\in\{0,1\}^2$. Here $x=(x_1,\dots,x_M)$ with $x_l\in\{0,1\}^b$, and $T^{\otimes M}(x,y,z)=\prod_lT(x_l,y_l,z_l)$. There are $4^3-1=63\ge8$ triples $(\alpha,\beta,\gamma)\ne(00,00,00)$. Fix eight distinct ones, $\tau_1,\dots,\tau_8$, and define
\[
\Phi(x',y',z')=2^{-t/2}\cdot\begin{cases}T^{\otimes M}(x,y,z)&\text{if }\alpha=\beta=\gamma=00,\\ z_r&\text{if }x=y=z=0\text{ and }(\alpha,\beta,\gamma)=\tau_r,\\ 0&\text{otherwise.}\end{cases}
\]
The eight padding entries sit at distinct basis indices outside the $00$-sub-block. By \eqref{eq:eight}, $\|\Phi\|^2=2^{-t}(s+\sum_r|z_r|^2)=1$. This is an identity in $K$, so it holds under both archimedean embeddings. The entries lie in $\Z[\zeta_8][2^{-1/2}]=\Z[i,1/\sqrt2]$, since $2^{-1/2}=(\zeta_8+\zeta_8^{-1})/2$ and $\zeta_8=(1+i)/\sqrt2$.

\emph{The value.} At $o_1$, which holds $(x',y')$, apply the projection $e_{(x,\alpha)(y,\beta)}\mapsto[\alpha=\beta=00]\,e_{xy}$. Apply the analogous projections at $o_2$ and $o_3$. A term of $\hat\Phi$ survives iff $\alpha=\beta=00$, $\beta=\gamma=00$ and $\gamma=\alpha=00$, so the result is $2^{-t/2}\widehat{T^{\otimes M}}=2^{-t/2}\hat T^{\otimes M}$. By (A0), $H(\hat\Phi)\ge H(\hat T^{\otimes M})=M(3b+\eta_0)\ln2=(3b'+M\eta_0-6)\ln2$.

\emph{Integer case.} Now $s\in\Z_{>0}$. Choose $t$ even with $2^t\ge s$ and write $2^t-s=\sum_{r\le4}a_r^2$. One padding qubit per block already gives $2^3-1=7\ge4$ free triples, and the same construction gives $\Phi=2^{-t/2}w$ with $w$ integral and $H(\hat\Phi)\ge(3b'+M\eta_0-3)\ln2$.
\end{proof}

\subsection{Exact synthesis}

\idea The dyadic construction has a circuit advantage. Amy, Glaudell and Ross \cite{AGR} can reduce the entire vector to a basis state with real dyadic operations, which lets us prepare the same witness using either CCZ or $T$ gates. The more general ring gives a separate route using Giles and Selinger \cite{GS}.

Write $\gateH$ for a Hadamard gate, to distinguish it from the price $H$.
\begin{proposition}\label{prop:synth}
\begin{enumerate}
\item[(a)] Every unit vector $\Phi$ with entries in $\Z[i,1/\sqrt2]$ is prepared exactly from $\ket{0\cdots0}$ by a Clifford$+T$ circuit that uses at most one ancilla and returns it to $\ket0$.
\item[(b)] Every unit vector $\Phi\in\Z[\frac12]^{2^m}$ is prepared exactly from $\ket{0^m}$ by a circuit over the gate set $\{X,\mathrm{CX},\mathrm{CCX},\gateH\otimes\gateH\}$ that uses one ancilla and returns it to $\ket0$. Hence $\Phi$ is prepared exactly by a Clifford$+\mathrm{CCZ}$ circuit, and also by a Clifford$+T$ circuit with $T$-count seven times its $\mathrm{CCZ}$-count.
\end{enumerate}
\end{proposition}
\begin{proof}
(\textit{a}) This is the exact-synthesis theorem of Giles and Selinger \cite{GS}, extending Kliuchnikov, Maslov and Mosca \cite{KMM}. Their algorithm reduces any unit vector over $\Z[i,1/\sqrt2]$ to a standard basis vector by two-level operations, each of which is a Clifford$+T$ circuit with at most one ancilla. Inverting the reduction prepares the vector.

\noindent(\textit{b}) By \cite[Lemma~5.4]{AGR}, there are generators $G_1,\dots,G_\ell$ from $\{(-1)_{[a]},X_{[a,b]},(\gateH\otimes\gateH)_{[a,b,c,d]}\}$ with $G_1\cdots G_\ell\Phi=e_0$. Each generator is an orthogonal involution over $\Z[\frac12]$, so $\Phi=Ve_0$ with $V=G_\ell\cdots G_1\in U_{2^m}(\Z[\frac12])$. By \cite[Corollary~5.6]{AGR}, $V$ is represented exactly by a circuit over $\{X,\mathrm{CX},\mathrm{CCX},\gateH\otimes\gateH\}$ with a single ancilla. Next, $\mathrm{CCX}=(1\otimes1\otimes\gateH)\,\mathrm{CCZ}\,(1\otimes1\otimes\gateH)$. Finally, $\mathrm{CCZ}$ has an exact Clifford$+T$ circuit with seven $T$ or $T^\dagger$ gates \cite[Figure~4.9]{NC}.
\end{proof}

\subsection{Heights}

\begin{lemma}\label{lem:height}
\begin{enumerate}
\item[(a)] \emph{(Galois unitarity.)} Let $\Phi\otimes\ket0=U\ket{0\cdots0}$ with $U$ a Clifford$+T$ circuit (gates $\gateH,S,T,T^\dagger,\mathrm{CNOT}$, Paulis, phases $\zeta_8^j$) containing $C_H$ Hadamard gates. Then $\Phi$ has entries in $K$, $F_{v_1}(\hat\Phi)=F_{v_3}(\hat\Phi)=1$, and $h(\hat\Phi)\le\frac{C_H}2\ln2$.
\item[(b)] If $\Phi=2^{-t/2}w$ is a unit vector with $w$ integral and $t$ even, then $F_{v_1}(\hat\Phi)=F_{v_3}(\hat\Phi)=1$ and $h(\hat\Phi)\le\frac t2\ln2$.
\item[(c)] For every nonzero $X$ over $K$, $h(\hat X)=h(X)\ge\frac12\ln|\supp X|$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:lift}, $F_v(\hat\Phi)=F_v(\Phi)$.

\noindent(\textit{a}) $\mathrm{Gal}(K/\Q)$ acts entrywise by $\zeta_8\mapsto\zeta_8^j$, $j$ odd. It sends $T$ to $\mathrm{diag}(1,\zeta_8^j)$, $S$ to $S$ or $S^\dagger$, $\gateH=\frac1{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}$ to $\pm\gateH$ (since $\sqrt2\mapsto\pm\sqrt2$), and fixes $\mathrm{CNOT}$ and the Paulis up to unitary signs. So every conjugate of $U$ is unitary, every conjugate of $\Phi$ is a unit vector, and $F_{v_1}=F_{v_3}=1$. At an odd place $|\sqrt2|_v=1$, so all gate entries are $v$-integral. The max norm is submultiplicative for matrix products at finite places (ultrametric inequality), so $F_v(\Phi)\le1$. At $\pp$, $|1/\sqrt2|_\pp=2^{1/2}$ and every other gate has max norm at most $1$, so $F_\pp(\Phi)\le2^{C_H/2}$. With $n_\pp=1$ this gives $h\le\frac{C_H}2\ln2$.

\noindent(\textit{b}) $\Phi$ is rational, so both archimedean norms equal $\|\Phi\|_2=1$, every odd place gives $F_v\le1$, and $F_\pp(\Phi)\le|2^{-t/2}|_\pp=2^{t/2}$.

\noindent(\textit{c}) Let $s=|\supp X|$. At an archimedean place the arithmetic--geometric mean inequality gives
\[
\ln F_v(X)=\tfrac12\ln\sum_{i\in\supp X}|X_i|_v^2\ge\tfrac12\ln s+\tfrac1s\sum_{i\in\supp X}\ln|X_i|_v.
\]
 At a finite $v$, $\ln F_v(X)\ge\frac1s\sum_{i\in\supp X}\ln|X_i|_v$. Sum with weights $n_v$, and use $\sum_{v\mid\infty}n_v=1$ and the product formula for each $X_i\ne0$.
\end{proof}

\begin{theorem}[The witness]\label{thm:witness}
Assume (A0). There are $b\ge1$, an even $t\ge0$, and a unit vector $\Phi=2^{-t/2}w\in\Z[\frac12]^{2^{3b}}$ with $w$ integral, satisfying all three properties below.
\begin{enumerate}
\item[(i)] $H(\hat\Phi)=(3b+\eta)\ln2$ with $0<\eta\le\etam(b)=(\sqrt3-\frac32)b$.
\item[(ii)] $\Phi$ is prepared exactly from $\ket{0\cdots0}$ by a Clifford$+\mathrm{CCZ}$ circuit with some number $C_{\mathrm{CCZ}}\ge1$ of $\mathrm{CCZ}$ gates, and by a Clifford$+T$ circuit with $C_T=7C_{\mathrm{CCZ}}$ gates $T^{\pm1}$, each with one clean ancilla.
\item[(iii)] $F_{v_1}(\hat\Phi)=F_{v_3}(\hat\Phi)=1$, $|\supp\Phi|>2^{2b}$, and $b\ln2<h(\hat\Phi)\le\frac t2\ln2$.
\end{enumerate}
\end{theorem}
\begin{proof}
Apply Proposition~\ref{prop:expensive} with $F=\Q$, then the integer case of Proposition~\ref{prop:pad}, and rename $b'$ as $b$. This gives (i), with $\eta\le\etam$ by Lemma~\ref{lem:Hbounds}(c). Proposition~\ref{prop:synth}(b) gives (ii). Here $C_{\mathrm{CCZ}}\ge1$, since circuits over $\{X,\mathrm{CX},\gateH\otimes\gateH\}$ alone prepare stabilizer vectors, whose lifts are cheap by Lemma~\ref{lem:Hbounds}(a). For (iii), Lemma~\ref{lem:Hbounds}(d) and (i) give $\frac32\ln|\supp\Phi|>3b\ln2$. Now use Lemma~\ref{lem:height}(b),(c).
\end{proof}

The same construction with $F=K$ and the first case of Proposition~\ref{prop:pad} gives witnesses over $\Z[i,1/\sqrt2]$ prepared by Clifford$+T$ (Proposition~\ref{prop:synth}(a)), with $h\le\frac{C_H}2\ln2$ by Lemma~\ref{lem:height}(a). For $\ket{\mathrm{CCZ}}$ we need the dyadic witness, which is why Theorem~\ref{thm:witness} uses $F=\Q$.

\section{The approximate lower bound}

\idea Compare the lift of the ideal tensor power with two summands, the proposed approximation and its error. We will price the first through its stabilizer expansion and the second through its norm. We use the local sum inequality only once, to combine these two bounds.

Throughout this section, assume Hypothesis~A. Fix $\Phi$, $b$, $\eta$ as in Theorem~\ref{thm:witness}, and put
\[
\nu:=\frac{h(\hat\Phi)}{n_{v_1}\ln2}=\frac{2h(\hat\Phi)}{\ln2}\in(2b,\,t].
\]
For $N\ge1$, the vector $\Phi^{\otimes N}$ lives on $3bN$ qubits, divided into three blocks of $bN$ qubits by grouping the blocks of the copies. Thus $\widehat{\Phi^{\otimes N}}=\hat\Phi^{\otimes N}$. Write $\mathcal P_\lambda$ for the support of $\mu_\lambda$.

\subsection{Why large coefficients disappear}

\idea Apply scalar invariance before the norm enters the calculation. We can do this even for transcendental coefficients because we may approximate them one at a time over $K$ in a fixed finite expansion. Only the local functional must be continuous.

\begin{lemma}[Coefficient-blowup bypass]\label{lem:bypass}
Let $\lambda>0$, $P\in\mathcal P_\lambda$, $N\ge1$, and $v=\sum_{j=1}^kc_j\sigma_j\ne0$ with $c_j\in\C$ and $\sigma_j$ stabilizer vectors on $3bN$ qubits. Then
\[
P(\hat v)\le3bN\ln2+\tfrac32\ln k+\lambda\ln\|v\|_2 .
\]
\end{lemma}
\begin{proof}
Drop the terms with $c_j\sigma_j=0$. This only decreases $k$. By (S2), $\sigma_j=\alpha_j\sigma'_j$ with $\sigma'_j$ having entries in $\{0,\pm1,\pm i\}\subset K$. Absorb $\alpha_j$ into $c_j$. Choose $c_{j,m}\in K^\times$ with $\iota_1(c_{j,m})\to c_j$, and put $v_m=\sum_jc_{j,m}\sigma'_j$. Then $v_m\to v\ne0$, so $v_m\ne0$ for large $m$. Discard the other $m$. The lifts $c_{j,m}\hat\sigma'_j$ are nonzero $K$-tensors with $H(c_{j,m}\hat\sigma'_j)=H(\hat\sigma'_j)\le3bN\ln2$, by scalar invariance and Lemma~\ref{lem:Hbounds}(a). By Lemma~\ref{lem:Hbounds}(b), $H(\hat v_m)\le3bN\ln2+\frac32\ln k$, a bound independent of the coefficients $c_{j,m}$. By (A2) and Lemma~\ref{lem:lift},
\[
P(\hat v_m)\le H(\hat v_m)+\lambda\ln F_{v_1}(\hat v_m)\le3bN\ln2+\tfrac32\ln k+\lambda\ln\|\iota_1(v_m)\|_2 .
\]
Since $\hat v_m\to\hat v$ on a fixed format, (A3) gives $P(\hat v)=\lim_mP(\hat v_m)$, and $\|\iota_1(v_m)\|\to\|v\|$.
\end{proof}

The point is that $H$ is scale-invariant and the norm penalty sees only $\|v\|$, never the coefficients $c_j$. These can be exponentially large in $k$, because stabilizer Gram matrices can be ill-conditioned, but they do not enter the bound. Applying an ordinary sum rule for $P$ directly to the summands $c_j\hat\sigma_j$ would instead cost $\lambda\ln\max_j|c_j|$.

\begin{lemma}[Centroid upper bound]\label{lem:centroid}
Let $\lambda>0$, $P\in\mathcal P_\lambda$, $N\ge1$ and $e\in(\C^2)^{\otimes3bN}$ nonzero. Then
\[
P(\hat e)\le(3b+\etam)N\ln2+\lambda\ln\|e\|_2,\qquad\etam=(\sqrt3-\tfrac32)b .
\]
\end{lemma}
\begin{proof}
Choose $K$-tables $e_m\to e$ with $e_m\ne0$. By Lemma~\ref{lem:Hbounds}(c) with $B=bN$, $H(\hat e_m)\le(3bN+\etam(bN))\ln2=(3b+\etam)N\ln2$. Then (A2) gives $P(\hat e_m)\le(3b+\etam)N\ln2+\lambda\ln\|\iota_1(e_m)\|$, and we pass to the limit with (A3).
\end{proof}

\subsection{Separating the approximation from the error}

\begin{proposition}[Single-exponential lower bound for $\Phi^{\otimes N}$]\label{prop:singleexp}
Let $0<\lambda<\eta/\nu$, $g:=\eta-\lambda\nu>0$ and $w'':=\frac32+2\lambda$. Put
\[
a':=\frac{\etam-g}{\lambda}>0,\qquad\kappa:=\frac{w''+1}{\lambda}.
\]
For every $N\ge1$ and every $\delta\le2^{-a'N-\kappa}$,
\[
\log_2\chi_\delta(\Phi^{\otimes N})\ge\tfrac23\,gN-\tfrac23(w''+\lambda).
\]
For $\lambda=\eta/(2\nu)$ we have $g=\eta/2$, $a'=2\nu(\etam-\eta/2)/\eta$, and the rate is $\frac\eta3N$.
\end{proposition}
\begin{proof}
\emph{Step 1. Choose a local functional.} Apply the gap bound \eqref{eq:gap} to $T=\hat\Phi$. Every summand is nonnegative, so keeping only $v_1$, where $F_{v_1}(\hat\Phi)=1$ and $n_{v_1}=\frac12$, gives
\[
\mathbb E_{\mu_\lambda}P(\hat\Phi)\ge H(\hat\Phi)-\frac{\lambda h(\hat\Phi)}{n_{v_1}}=(3b+\eta-\lambda\nu)\ln2=(3b+g)\ln2 .
\]
The function $P\mapsto P(\hat\Phi)$ is continuous for pointwise convergence. The set where it is at least its finite mean has positive measure. A Radon probability assigns full mass to its support, since every compact subset of the complement is covered by finitely many null open sets. Hence this set meets the support. Fix $P\in\mathcal P_\lambda$ with $P(\hat\Phi)\ge(3b+g)\ln2$. By (A1), $P(\hat\Phi^{\otimes N})=NP(\hat\Phi)\ge N(3b+g)\ln2$ for every $N$. From now on $P$ is a single functional, and every rule used below holds for it.

\emph{Step 2. Price the error.} Let $u$ satisfy $\|u-\Phi^{\otimes N}\|\le\delta<1$ and $\chi(u)=k$. Then $u\ne0$ and $\|u\|\le2$. Put $e=\Phi^{\otimes N}-u$, so $\hat\Phi^{\otimes N}=\hat u+\hat e$ by linearity of the lift. By Lemma~\ref{lem:bypass}, $P(\hat u)\le3bN\ln2+\frac32\ln k+\lambda\ln2$. If $e\ne0$, Lemma~\ref{lem:centroid} gives
\[
\begin{aligned}
P(\hat e)&\le(3b+\etam)N\ln2+\lambda\ln\delta\le(3b+\etam)N\ln2-\big((\etam-g)N+w''+1\big)\ln2\\
&=N(3b+g)\ln2-(w''+1)\ln2 .
\end{aligned}
\]
If $e=0$, then $P(\hat e)=-\infty$.

\emph{Step 3. Compare the two summands.} By \eqref{eq:sum}, $N(3b+g)\ln2\le P(\hat\Phi^{\otimes N})\le\max(P(\hat u),P(\hat e))+w''\ln2$. By Step 2, $P(\hat e)+w''\ln2<N(3b+g)\ln2$, so the maximum is $P(\hat u)$ and
\[
3bN\ln2+\tfrac32\ln k+\lambda\ln2\ge N(3b+g)\ln2-w''\ln2 .
\]
Hence $\log_2k\ge\frac23(gN-w''-\lambda)$. Finally, $a'>0$ because $g<\eta\le\etam$.
\end{proof}

\subsection{Returning to the two magic states}
\idea A fixed postselection might magnify a small error. We keep all measurement outcomes, correct the ideal branch by a Clifford, and average the squared errors to find a branch with no loss after rescaling. For the $T$ gadget compare \cite[Lemma~3.6]{MT}.

\begin{lemma}[Lossless deterministic injection and $Z$-basis monotonicity]\label{lem:inject}
Let $\psi_0$ be $\ket T$ ($q_0=1$) or $\ket{\mathrm{CCZ}}=\mathrm{CCZ}\ket{{+}{+}{+}}$ ($q_0=3$).
\begin{enumerate}
\item[(a)] Suppose a unit vector $\Phi$ on $m$ qubits is prepared exactly from $\ket{0^m}$, with clean ancillas, by a circuit of Clifford gates and $C$ non-Clifford gates, where these are $T$ or $T^\dagger$ if $\psi_0=\ket T$ and $\mathrm{CCZ}$ if $\psi_0=\ket{\mathrm{CCZ}}$. Then there are stabilizer operations $S_x$, $x\in\{0,1\}^{q_0C}$, from $q_0C$ qubits to $m$ qubits, with
\[
\sum_x\|S_xe\|^2\le\|e\|^2\ \ \text{for all }e,\qquad S_x\big(\psi_0^{\otimes C}\big)=2^{-q_0C/2}e^{i\theta_x}\Phi .
\]
Consequently $\chi_\delta(\psi_0^{\otimes CN})\ge\chi_\delta(\Phi^{\otimes N})$ for all $N\ge1$ and $\delta\in(0,1)$.
\item[(b)] For all $m\le n$ and $\delta\in(0,1)$, $\chi_\delta(\psi_0^{\otimes n})\ge\chi_\delta(\psi_0^{\otimes m})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(\textit{a}) \emph{One gadget.} Let $\xi$ be any vector on the system, with the gate acting on $q_0$ of its qubits, and adjoin a fresh copy of $\psi_0$. Let $V$ be the CNOTs from the $q_0$ gate qubits to the $q_0$ qubits of the copy. For $y\in\{0,1\}^{q_0}$ put $K_y=C_y(1\otimes\bra y)V$ with a Clifford $C_y$ chosen below. Then $\sum_yK_y^\dagger K_y=V^\dagger(1\otimes\sum_y\ket y\bra y)V=1$. Write $\xi=\sum_z\xi_z\ket z$ on the gate qubits. For $\ket T=2^{-1/2}\sum_a\zeta_8^a\ket a$, projecting the copy onto $\bra y$ forces $a=y\oplus z$, giving $2^{-1/2}\sum_z\zeta_8^{y\oplus z}\xi_z\ket z$. This is $2^{-1/2}T\xi$ for $y=0$ and $2^{-1/2}\zeta_8T^\dagger\xi$ for $y=1$. Take $C_0=1$ and $C_1=S$, using $ST^\dagger=T$. For $T^\dagger$, compose with $S^\dagger$, since $T^\dagger=S^\dagger T$. For $\ket{\mathrm{CCZ}}=2^{-3/2}\sum_a(-1)^{f(a)}\ket a$ with $f(a)=a_1a_2a_3$, the same computation gives $2^{-3/2}\sum_z(-1)^{f(z\oplus y)}\xi_z\ket z$. Here $f(z\oplus y)+f(z)$ is a polynomial in $z$ of degree at most two over $\F_2$, so $C_y=\mathrm{diag}((-1)^{f(z\oplus y)+f(z)})$ is a product of $\mathrm{CZ}$, $Z$ and a sign, hence Clifford. Then $C_y$ maps the result to $2^{-3/2}\mathrm{CCZ}\,\xi$. In both cases $K_y(\xi\otimes\psi_0)=2^{-q_0/2}e^{i\theta_y}G\xi$ for \emph{every} $\xi$, where $G$ is the gate. So each outcome has probability exactly $2^{-q_0}$, on normalized ideal input. The estimate for perturbed inputs comes from averaging below.

\emph{Composition.} Write the circuit as $W_CG_C\cdots W_1G_1W_0$ with Clifford $W_i$. For $x=(y_1,\dots,y_C)$ put
\[
S_x(e)=(1_m\otimes\bra{0_{\rm anc}})\,W_C\,K^{(C)}_{y_C}\,W_{C-1}\cdots K^{(1)}_{y_1}\,W_0\big(\ket{0^{m}}\ket{0_{\rm anc}}\otimes e\big),
\]
where $K^{(i)}$ acts on the gate qubits of $G_i$ and on the $i$-th copy register of $e$. Each $S_x$ is a stabilizer operation. Telescoping the identities $\sum_yK_y^{\dagger}K_y=1$ through the unitaries $W_i$ gives $\sum_xS_x^\dagger S_x\le1$. The inequality comes from the final contraction with $\bra{0_{\rm anc}}$. On $e=\psi_0^{\otimes C}$ every gadget applies its gate with factor $2^{-q_0/2}e^{i\theta}$, and the ancilla returns to $\ket0$, so $S_x(\psi_0^{\otimes C})=2^{-q_0C/2}e^{i\theta_x}\Phi$.

\emph{Losslessness.} The maps $S_{x_1}\otimes\cdots\otimes S_{x_N}$ have the same two properties for $\psi_0^{\otimes CN}$ and $\Phi^{\otimes N}$, with $2^{q_0CN}$ outcomes $\mathbf x$. If $\|u-\psi_0^{\otimes CN}\|\le\delta$, then
\[
\sum_{\mathbf x}\big\|S_{\mathbf x}u-2^{-q_0CN/2}e^{i\theta_{\mathbf x}}\Phi^{\otimes N}\big\|^2=\sum_{\mathbf x}\|S_{\mathbf x}(u-\psi_0^{\otimes CN})\|^2\le\delta^2 .
\]
So some $\mathbf x$ has $\|u'-\Phi^{\otimes N}\|\le\delta$ for $u'=2^{q_0CN/2}e^{-i\theta_{\mathbf x}}S_{\mathbf x}u$, and $\chi(u')\le\chi(u)$ by (S1).

\noindent(\textit{b}) For every $x\in\{0,1\}^{q_0}$, $|\langle x|\psi_0\rangle|=2^{-q_0/2}$. Let $\|u-\psi_0^{\otimes n}\|\le\delta$ and contract the last $q_0(n-m)$ qubits with $\bra x$, $x\in\{0,1\}^{q_0(n-m)}$. Then $(1\otimes\bra x)\psi_0^{\otimes n}=2^{-q_0(n-m)/2}e^{i\theta_x}\psi_0^{\otimes m}$ and $\sum_x\|(1\otimes\bra x)(u-\psi_0^{\otimes n})\|^2=\|u-\psi_0^{\otimes n}\|^2\le\delta^2$. So some $x$ gives $u'=2^{q_0(n-m)/2}e^{-i\theta_x}(1\otimes\bra x)u$ with $\|u'-\psi_0^{\otimes m}\|\le\delta$ and $\chi(u')\le\chi(u)$.
\end{proof}

\subsection{Conclusion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\psi_0\in\{\ket T,\ket{\mathrm{CCZ}}\}$, and let $C=C_T$ or $C=C_{\mathrm{CCZ}}$ from Theorem~\ref{thm:witness}(ii). Take $\lambda=\eta/(2\nu)$ in Proposition~\ref{prop:singleexp}, with $a',\kappa,w''$ as there, and put
\[
c:=\frac{\eta}{3C},\qquad a:=\frac{a'}{C}=\frac{2\nu(\etam-\eta/2)}{\eta\,C}.
\]
Given $n\ge1$ and $\delta\in(0,1)$, let $N=\min\big(\lfloor n/C\rfloor,\lfloor(\log_2(1/\delta)-\kappa)/a'\rfloor\big)$. If $N\ge1$, then $\delta\le2^{-a'N-\kappa}$ and $CN\le n$. Lemma~\ref{lem:inject} and Proposition~\ref{prop:singleexp} give
\[
\chi_\delta(\psi_0^{\otimes n})\ge\chi_\delta(\psi_0^{\otimes CN})\ge\chi_\delta(\Phi^{\otimes N})\ge2^{\eta N/3-2(w''+\lambda)/3}.
\]
Since $N\ge\min(n/C,(\log_2(1/\delta)-\kappa)/a')-1$, we have $2^{\eta N/3}\ge2^{-\eta/3}\min\big(2^{cn},\,2^{-c\kappa/a}\delta^{-c/a}\big)$. If $N\le0$, then either $n<C$, so $2^{cn}<2^{\eta/3}$, or $\delta>2^{-a'-\kappa}$, so $\delta^{-c/a}<2^{c(a'+\kappa)/a}$. In both cases the minimum is bounded by a constant, while $\chi_\delta\ge1$. This proves the bound for each $\psi_0$ with some $\gamma_0>0$. For a common pair choose $C=C_T$ in both formulas and take the smaller prefactor. Indeed $C_T\ge C_{\mathrm{CCZ}}$ and $c/a$ is independent of $C$, so this only weakens the exponential term. The bound $c/(2a)<0.02$ is Proposition~\ref{prop:ks}(c). The constants depend on $\Phi$, which comes from Zorn's lemma and compactness (Proposition~\ref{prop:expensive}, \cite[Lemma~A.5]{AC}), so they are ineffective.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:regimes}]
(i) With $\delta=2^{-an}$, $\delta^{-c/a}=2^{cn}$. (ii) With $\delta=2^{-n^\varepsilon}$, $\delta^{-c/a}=2^{(c/a)n^\varepsilon}\le2^{cn}$ for large $n$. (iii) For $n\ge2$, $\delta=n^{-C}\in(0,1)$ gives $\delta^{-c/a}=n^{Cc/a}\le2^{cn}$ for large $n$, and $Cc/a>2$ iff $C>2a/c$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[->,ink] (0,0)--(11.9,0) node[right] {$t$};
\draw[->,ink] (0,0)--(0,2.65);
\draw[ink!55,dashed] (0,2.05) node[left,ink] {$cn$} --(6.5,2.05)--(6.5,0);
\draw[sea,very thick] (0,0)--(6.5,2.05)--(11.4,2.05);
\fill[sea] (6.5,2.05) circle (2pt);
\node[sea,rotate=17.5,above] at (3.6,1.14) {slope $c/a$};
\node[sea,above] at (9.2,2.05) {all available copies};
\foreach \xx/\yy/\tt in {1.0/.315/{O(1)},2.8/.883/{C\log_2 n},4.6/1.451/{n^\varepsilon},6.5/2.05/{an},10.3/2.05/{n2^n}}{
\draw[ink!42,densely dotted] (\xx,0)--(\xx,\yy);
\fill[ink] (\xx,\yy) circle (1.4pt);
\node[below] at (\xx,0) {$\tt$};}
\node[ink,anchor=west] at (0.1,2.52) {$\min\{cn,(c/a)t\}$};
\end{tikzpicture}
\caption{The conditional exponent in Theorem~\ref{thm:main} as a function of precision $t=\log_2(1/\delta)$, omitting the additive constant $\log_2\gamma_0$. Marker positions are schematic. At fixed error this gives only a constant, so the nearly quadratic bound in Table~\ref{tab:regimes} is stronger. At zero error use Theorem~\ref{thm:exact} directly.}
\label{fig:tradeoff}
\end{figure}

\begin{remark}[General states]\label{rem:general}
For a general non-stabilizer $\psi$, Lemmas~\ref{lem:dense} and~\ref{lem:reduce} establish Zariski density of outputs of postselected stabilizer operations. A Zariski-dense set can miss a Euclidean ball. So the Euclidean openness of $\{P(\hat\Phi)>3b\ln2\}$ does not produce a lossless witness for $\psi$. Our transfer runs from hardness of the prepared witness to hardness of its input resources. It gives no lower bound for arbitrary outputs prepared from $\ket T$ or $\ket{\mathrm{CCZ}}$.
\end{remark}

\begin{remark}[Complex three-party cylinder rank]\label{rem:nof}
Under Hypothesis~A, let $\Phi$ be as in Theorem~\ref{thm:witness}, viewed as a real table on $X\times Y\times Z$ with $X=Y=Z=\{0,1\}^b$. A cylinder function $f_1(x,y)f_2(y,z)f_3(z,x)$ on the grouped $N$-copy blocks lifts to diagonal maps applied to $\hat1$, a product of three wires. Thus for factors over $K$ its lift has $H\le3bN\ln2$. The proof of Proposition~\ref{prop:singleexp} applies by first approximating all entries of the three factors of each cylinder and its coefficient over $K$, then passing to the limit as in Lemma~\ref{lem:bypass}. With $\lambda=\eta/(2\nu)$, any complex linear combination of cylinder functions within $\ell_2$ distance $2^{-a'N-\kappa}$ of $\Phi^{\otimes N}$ needs at least $2^{\eta N/3-O(1)}$ terms. The coefficients are unbounded, so this has no consequence for number-on-forehead communication complexity, and we make no claim for Boolean targets.
\end{remark}

\parthead{III}{What remains at constant error}
\section{Two limitations of the comparison}\label{sec:barriers}

\subsection{The flat-ceiling barrier}

\idea A product of shared indices is a collection of GHZ tensors with possibly inconvenient alphabet sizes. Round the logarithms of those sizes down to whole qubits, after grouping copies of the same label. The loss is bounded independently of the number of copies, and even a product of Bell pairs suffices for this comparison.

Let $\mathcal G$ be the class of functionals $G$ on complex placed tensors that are additive on products, nonincreasing under tensor restrictions, invariant under nonzero scalars, and satisfy $G(D_I(q))=W(I)\ln q$ for all finite $I$ and $q\ge1$. Pointwise suprema of families in $\mathcal G$ are also allowed (they need not be additive on arbitrary products, but remain additive on products of shared indices $Y$, where all members of $\mathcal G$ agree). This class contains the ordinary spectral functionals of \cite[Theorem~1.1]{ATG} and their supremum $P_2$ (in natural-log units, where the normalized mean width $\Delta$ equals $W$). The restriction of these axioms to $S_4$ also covers $H_\C$. Fix a finite $S\subset\R^2$ with $W(S)>0$ and a \emph{qubit format} with $n_x$ qubits at each $x\in S$. A product of shared indices $Y=\bigotimes_\nu D_{I_\nu}(d_\nu)$ with $|I_\nu|\ge2$ \emph{fits} the format if $\prod_{\nu:x\in I_\nu}d_\nu\le2^{n_x}$ for each $x$. Embed it by injections of bases, which do not change values. Put $w(Y)=\sum_\nu W(I_\nu)\ln d_\nu$. Every $G\in\mathcal G$ gives $G(Y)=w(Y)$.

\begin{theorem}[Flat-ceiling barrier]\label{thm:flat}
\begin{enumerate}
\item[(a)] \emph{(Rounding.)} For $Y$ fitting the format, the tensor $\sigma_Y=\bigotimes_\nu D_{I_\nu}(2^{\lfloor\log_2d_\nu\rfloor})$ fits the format, is a stabilizer vector (a product of GHZ states in the computational basis, with unused qubits in $\ket0$), and satisfies $G(\sigma_Y)\ge w(Y)-c_Y$ for all $G\in\mathcal G$, where $c_Y=\ln2\sum_\nu W(I_\nu)$. The same $c_Y$ works for every tensor power $Y^{\otimes n}$.
\item[(b)] \emph{(Bell pairs suffice.)} For finite $I\subset\R^2$ and any closed tour $x_1,\dots,x_m,x_{m+1}=x_1$ through $I$, $W(I)\le\frac12\sum_i|x_i-x_{i+1}|$. Hence some product of Bell pairs $\beta_Y$ in the format has $G(\beta_Y)\ge w(Y)-\ln2\sum_\nu\mathrm{TSP}(I_\nu)$, uniformly over tensor powers.
\item[(c)] \emph{(Triangle lift.)} In the lift format of $3b$ qubits, with $2b$ qubits at each vertex of the unit triangle $\Delta$, every product of shared indices that fits has $w(Y)\le3b\ln2=G(\widehat{\ket+^{\otimes3b}})$. Every lifted stabilizer vector has $G\le3b\ln2$ for $H$ on $K$-valued representatives and $H_\C$ over $\C$. In particular the expensive witnesses of Theorem~\ref{thm:witness}, with $H(\hat\Phi)>3b\ln2$, are not products of shared indices up to local invertible maps.
\item[(d)] \emph{(Consequence.)} Consider any inequality of the form
\[
\max_{j\le k}G(s_j)+W(S)\ln k\ \ge\ w(Y)-E \qquad (E\ge0),
\]
valid for all decompositions $X=\sum_{j\le k}c_js_j$ of tensors $X$ satisfying a closeness condition to $Y$. Combine it with any bound $G(s)\le B$ valid for all stabilizer vectors $s$ in the format. This gives $\ln k\ge (w(Y)-E-B)/W(S)$, whose right side is at most $c_Y/W(S)$. So it never exceeds a constant independent of the tensor power.
\end{enumerate}
\end{theorem}
\begin{proof}
(\textit{a}) The qubit count at $x$ is $\sum_{\nu:x\in I_\nu}\lfloor\log_2d_\nu\rfloor\le n_x$. $D_I(2^r)$ with $r$ qubits at each point of $I$ is a product of $r$ GHZ states $\sum_{j\in\{0,1\}}\ket j^{\otimes|I|}$, hence stabilizer. By additivity, $G(\sigma_Y)=\sum_\nu W(I_\nu)\lfloor\log_2d_\nu\rfloor\ln2\ge\sum_\nu W(I_\nu)(\ln d_\nu-\ln2)$. For $Y^{\otimes n}=\bigotimes_\nu D_{I_\nu}(d_\nu^n)$ the loss is again at most $\ln2\sum_\nu W(I_\nu)$.

\noindent(\textit{b}) For a direction $g$, the range of $\langle g,x\rangle$ over $I$ is at most $\frac12\sum_i|\langle g,x_i-x_{i+1}\rangle|$, because a closed tour passes through the minimum and the maximum. By symmetry $W(I)=\frac{\sqrt{2\pi}}2\mathbb E_g\,\mathrm{range}$, and $\mathbb E|\langle g,z\rangle|=|z|\sqrt{2/\pi}$, so $W(I)\le\frac12\sum_i|x_i-x_{i+1}|$. Replace each label $D_{I_\nu}(d_\nu)$ by wires $D_{\{x_i,x_{i+1}\}}(2^{\lfloor\frac12\log_2d_\nu\rfloor})$ along a shortest Hamiltonian tour of length $\mathrm{TSP}(I_\nu)$, traversing the single edge twice for two points. Each point lies on two tour edges and uses at most $\log_2d_\nu$ qubits. The value is at least $\frac12\mathrm{TSP}(I_\nu)(\log_2d_\nu-2)\ln2\ge W(I_\nu)\ln d_\nu-\mathrm{TSP}(I_\nu)\ln2$.

\noindent(\textit{c}) On $\Delta$, $W(I)=|I|/2$ for $|I|\in\{2,3\}$. So $w(Y)=\frac12\sum_\nu|I_\nu|\ln d_\nu=\frac12\sum_{x\in\Delta}\sum_{\nu:x\in I_\nu}\ln d_\nu\le\frac12\cdot3\cdot2b\ln2$. The lift of the constant table is a product of three wires of dimension $2^b$. The second claim is Lemma~\ref{lem:Hbounds}(a) and Lemma~\ref{lem:HC}. The last claim follows by passing to $H_\C$, which agrees on our witness and is invariant under complex local invertible maps.

\noindent(\textit{d}) By (a), $B\ge G(\sigma_Y)\ge w(Y)-c_Y$, and $E\ge0$.
\end{proof}

\stage{Application to arithmetic tensor geometry.}
Use natural-log units throughout, multiplying the base-two inequalities in \cite{ATG} by $\ln2$. In each of the following applications we retain the hypotheses of the cited theorem, including existence of the relevant modular spectral flat when required. We need only the planar case. Write $P_2$ for the supremum of the ordinary planar spectral prices. For $X=\sum_{j\le k}c_js_j$, each price satisfies \eqref{eq:geosum}, hence
\[
P_2(X)\le\max_j P_2(s_j)+W(S)\ln k.
\]
\begin{itemize}
\item The two-error estimate \cite[Theorem~1.1]{ATG} gives $P_2(X)\ge w(Y)-E$ with $E=(\alpha+\beta)(w(Y)+\mathrm{diam}(S)\ln D_Y)+W(S)\ln3\ge0$. Here $\alpha,\beta$ are the nonnegative norm and congruence losses and $D_Y$ counts all entries. Its per-copy consequence \cite[Corollary~1.2]{ATG} gives the baseline $w(Y)$ in the limit. Rounding matches this baseline per copy.
\item In the modular estimate \cite[Theorem~8.1]{ATG}, the loss is $(\alpha+\beta)w(Y)+\alpha K_L+\beta K_G+W(S)h_{\rm ent}(1-\alpha-\beta,\alpha,\beta)$. The $K$'s are nonnegative excesses and $h_{\rm ent}$ is Shannon entropy in natural units. Even when the loss vanishes, part~(d) applies.
\item For Frobenius cosine $\gamma>0$, the correlation estimate \cite[Theorem~8.3]{ATG} has $E=W(S)\ln(\gamma^{-2})\ge0$. Corollary~8.4 of \cite{ATG} uses an average of ordinary prices. It is bounded by $P_2(X)$ and has the same value on all the shared labels. Thus using that average as a lower bound on $P_2$ cannot improve this comparison.
\end{itemize}

Singleton labels have value zero and can be omitted. Identical supports can be combined by multiplying their alphabets, so for fixed $S$ even the number of distinct rounding losses is uniformly bounded. Local invertible maps preserve geometric values, though arbitrary such maps need not preserve the error hypotheses. Clifford preprocessing permutes stabilizer states. Neither operation changes the ceiling argument when the corresponding lower estimate applies. In the lift format the comparison is exact by part~(c), since the all-plus lift already attains $3b\ln2$. These conclusions concern the combination of a shared-index lower estimate with a uniform stabilizer upper bound. They do not exclude other uses of \cite{ATG}.

\subsection{The Kalra--Sinha amplification gap}

\idea In the $T$ case, use its Clifford equivalence to the Hadamard magic state. Theorem~8 of \cite{KS} can reduce the relative infidelity $(1-F)/F$ by a factor $M$ at a rank cost of order $M$. Starting at fixed error, reaching distance $2^{-an}$ by this guarantee costs order $2^{2an}$, since infidelity scales as squared distance. An exponential gain from the comparison requires $c>2a$.
\begin{proposition}\label{prop:ks}
Let $K$ be a totally imaginary number field and assume the corresponding version of Hypothesis~A. Let $\Phi$ be a vector over $K$ on $3b$ qubits with $\|\iota_{v_1}\Phi\|=1$ and $H(\hat\Phi)=(3b+\eta)\ln2>3b\ln2$. Let $\nu=h(\hat\Phi)/(n_{v_1}\ln2)$.
\begin{enumerate}
\item[(a)] $\eta\le\etam=(\sqrt3-\frac32)b$, $|\supp\Phi|>2^{2b}$, and $h(\hat\Phi)>b\ln2$. Hence $\nu>b$ always, and $\nu>2b$ for $K=\Q(\zeta_8)$.
\item[(b)] For every $\lambda\in(0,\eta/\nu)$, the rate $c'=2g/3$ and error exponent $a'$ of Proposition~\ref{prop:singleexp} have the ratio below. When applicable, the injection of Lemma~\ref{lem:inject} divides both by $C$ and preserves the ratio.
\[
\frac c{2a}=\frac{c'}{2a'}=\frac{g(\eta-g)}{3\nu(\etam-g)}<\frac{\etam}{3\nu}<\frac{\sqrt3-\frac32}3<0.078 .
\]
\item[(c)] For $K=\Q(\zeta_8)$ and $\lambda=\eta/(2\nu)$, the constants of Theorem~\ref{thm:main} satisfy
\[
\frac c{2a}=\frac{\eta^2}{12\nu(\etam-\eta/2)}\le\frac{\eta}{6\nu}<\frac{\sqrt3-\frac32}{12}<0.0194<0.02 .
\]
\end{enumerate}
In particular the amplification theorem \cite[Theorem~8]{KS}, which needs $c>2a$, does not apply to any constants this method produces, for any witness, field or $\lambda$. Changing the error convention changes $a$ by a factor of at most $2$ (Lemma~\ref{lem:conv}), which does not affect this conclusion.
\end{proposition}
\begin{proof}
(\textit{a}) $\eta\le\etam$ by Lemma~\ref{lem:Hbounds}(c). The support bound follows from Lemma~\ref{lem:Hbounds}(d), and then $h>b\ln2$ from Lemma~\ref{lem:height}(c), whose proof works over any number field. Finally, $n_{v_1}=2/[K:\Q]\le1$, and $n_{v_1}=\frac12$ for $\Q(\zeta_8)$.

\noindent(\textit{b}) Substitute $\lambda=(\eta-g)/\nu$ into $c'=2g/3$ and $a'=(\etam-g)/\lambda$. Since $(\eta-g)/(\etam-g)\le1$, the ratio is at most $g/(3\nu)<\eta/(3\nu)\le\etam/(3\nu)$. Now use $\nu>b$.

\noindent(\textit{c}) Take $g=\eta/2$, use $\etam-\eta/2\ge\eta/2$, then $\eta\le\etam$ and $\nu>2b$.
\end{proof}

The obstruction is structural. The norm penalty must beat the height $h(\hat\Phi)$, which is at least linear in the number of qubits, while the available gap $\eta\le(\sqrt3-\tfrac32)b<0.233\,b$ is a small fraction of it.

\section{A characterization by large norm penalties}

\idea Suppose the price stays high even when small norms are heavily discounted. Taking the penalty proportional to the number of copies can then make a fixed error cheap enough to discard. Conversely, if the price drops, a short decomposition lets us discard the terms with high geometric price because their norms must be exponentially small. The equivalence concerns approximation by low-price tensors, a larger class than sums of few lifted stabilizers.

Let $H_\C$ be as in Lemma~\ref{lem:HC}. For complex tensors on $\Delta$ (with a trivial leg at $R$) and $\lambda>0$, follow \cite[Section~A7]{AC} and put $w_\lambda=\frac32+\lambda$, $c_\lambda(X)=H_\C(X)+\lambda\ln\|X\|_F$ (with $c_\lambda(0)=-\infty$), and
\[
r_\lambda(X)=\inf_{X=\sum_iX_i}\soft_{w_\lambda}\big(c_\lambda(X_i)\big),\qquad p_\lambda(X)=\lim_{n\to\infty}\frac{r_\lambda(X^{\otimes n})}{n}.
\]

\begin{theorem}[Large-$\lambda$ equivalence]\label{thm:lambda}
Assume (A0). For a unit vector $\Phi\in(\C^2)^{\otimes3b}$ the following are equivalent.
\begin{enumerate}
\item[(1)] $\liminf_{\lambda\to\infty}p_\lambda(\hat\Phi)>3b\ln2$.
\item[(2)] There is $\varepsilon>0$ such that for every $\gamma>0$ and all large $n$, no tensor $Z_n$ in the format of $\hat\Phi^{\otimes n}$ with $H_\C(Z_n)\le(3b+\varepsilon)n\ln2$ satisfies $\|\hat\Phi^{\otimes n}-Z_n\|_F\le2^{-\gamma n}$.
\item[(3)] There are $\varepsilon,\delta_0>0$ such that for all large $n$, no tensor $Z_n$ in that format with $H_\C(Z_n)\le(3b+\varepsilon)n\ln2$ satisfies $\|\hat\Phi^{\otimes n}-Z_n\|_F\le\delta_0$.
\end{enumerate}
\end{theorem}

The proof uses the following properties of the envelope. \cite[Section~A7]{AC} states them for $H$ over $K$. We prove them here for $H_\C$.

\begin{lemma}\label{lem:envelope}
Let $\lambda>0$ and let $X,Y$ be nonzero complex tensors on $\Delta$ of one format. Then the following hold.
\begin{enumerate}
\item[(a)] $\lambda\ln\|X\|\le p_\lambda(X)\le r_\lambda(X)\le c_\lambda(X)$, and $p_\lambda(X^{\otimes n})=np_\lambda(X)$.
\item[(b)] $p_\lambda(X+Y)\le\soft_{w_\lambda}(p_\lambda(X),p_\lambda(Y))$ if $X+Y\ne0$.
\item[(c)] (Short decompositions.) For each $n$ there is a decomposition $X^{\otimes n}=\sum_{i\le m_n}T_i$ with $m_n=e^{o(n)}$ and $c_\lambda(T_i)\le np_\lambda(X)+o(n)$ for all $i$.
\end{enumerate}
\end{lemma}
\begin{proof}
Multiplying decompositions shows that $r$ is subadditive under products, because $c$ is additive and $\soft_w$ of a sum of two families is the sum of the $\soft_w$'s. So the limit exists, $p\le r$, and $p(X^{\otimes n})=np(X)$. Concatenating decompositions gives $r(\sum X_i)\le\soft_w(r(X_i))$.

\noindent(\textit{a}) $H_\C\ge0$ on nonzero tensors, $\soft_w$ increases with $w$, and $w\ge\lambda$. So $\soft_w(c(X_i))\ge\lambda\ln\sum\|X_i\|\ge\lambda\ln\|X\|$. Apply this to powers. Set $p(0)=r(0)=-\infty$ throughout.

\noindent(\textit{b}) Expand $(X+Y)^{\otimes m}$ into $2^m$ words. A word with $j$ factors $X$ is a local permutation of $X^{\otimes j}\otimes Y^{\otimes(m-j)}$, so its $r$-value equals that of this tensor. Hence $r((X+Y)^{\otimes m})\le\max_j[r(X^{\otimes j})+r(Y^{\otimes(m-j)})+w\ln\binom mj]+w\ln(m+1)$. Given $\epsilon>0$, there is $C_\epsilon$ with $r(X^{\otimes j})\le j(p(X)+\epsilon)+C_\epsilon$ for all $j\ge0$, and the same for $Y$. Also $\ln\binom mj\le mh(j/m)$, where $h$ is the binary entropy. Divide by $m$ and let $m\to\infty$ to get $p(X+Y)\le\max_{t\in[0,1]}[tp(X)+(1-t)p(Y)+wh(t)]+\epsilon$. The maximum equals $\soft_w(p(X),p(Y))$ by the Gibbs variational principle. Let $\epsilon\downarrow0$.

\noindent(\textit{c}) Given $\epsilon>0$, choose a sufficiently large $n_0$ and a decomposition $X^{\otimes n_0}=\sum_{i\le m}T_i$ with $\soft_w(c(T_i))\le n_0(p(X)+\epsilon)$. Raise it to the power $L$ and group the words by type. Words of one type are local permutations of each other, so they have equal $H_\C$ and equal norm. A type with $M$ words therefore has $c(\text{sum})\le c(\text{word})+w\ln M$, by Lemma~\ref{lem:HC} and the triangle inequality. Moreover $M e^{c(\text{word})/w}\le(\sum_ie^{c(T_i)/w})^L$. There are at most $(L+1)^m$ types. For $n=n_0L+r'$ with $r'<n_0$, multiply every term by $X^{\otimes r'}$. For each fixed $\epsilon$ the remainder costs $O_{\epsilon,X}(1)$ and the logarithm of the number of types is $o(n)$. Apply this with $\epsilon=1/j$, choosing increasing cutoffs beyond which both overheads are at most $n/j$, and use the $j$th construction between consecutive cutoffs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lambda}]
\emph{(1)$\Rightarrow$(3).} Suppose $p_\lambda(\hat\Phi)\ge(3b+\eta_\infty)\ln2$ for all $\lambda\ge\lambda_0$, with $\eta_\infty>0$. Put $\delta_0=\frac12\,2^{-4b/\eta_\infty}$ and $\varepsilon=\eta_\infty/2$. Let $\|\hat\Phi^{\otimes n}-Z\|_F\le\delta_0$. Then $Z\ne0$. Put $\tilde Z=Z/\|Z\|$ and $E=\hat\Phi^{\otimes n}-\tilde Z$, so that $\|E\|\le2\delta_0$. Take $\lambda_n=bn\ln2/\ln(1/(2\delta_0))$, which is at least $\lambda_0$ for large $n$. By Lemma~\ref{lem:envelope}(a), $p(\tilde Z)\le H_\C(Z)$. Any tensor in this format is a restriction of $D_{\{o_1,o_2\}}(d)\otimes D_{\{o_1,o_3\}}(d)$, $d=2^{2bn}$ (apply the tensor's coefficients at $o_1$), so $H_\C(E)\le4bn\ln2$, and $p(E)\le4bn\ln2+\lambda_n\ln(2\delta_0)=3bn\ln2$ (if $E=0$, $p(E)=-\infty$). By Lemma~\ref{lem:envelope}(a),(b),
\[
n(3b+\eta_\infty)\ln2\le p(\hat\Phi^{\otimes n})\le\max\big(H_\C(Z),3bn\ln2\big)+\big(\tfrac32+\lambda_n\big)\ln2 .
\]
In fact $\lambda_n=\eta_\infty n/4$. So for large $n$ the maximum is $H_\C(Z)\ge(3b+\frac34\eta_\infty)n\ln2-\frac32\ln2>(3b+\varepsilon)n\ln2$.

\emph{(3)$\Rightarrow$(2).} Immediate, since $2^{-\gamma n}\le\delta_0$ for large $n$.

\emph{(2)$\Rightarrow$(1).} Suppose (1) fails, and let $\varepsilon>0$. There is $\lambda$ with $p_\lambda(\hat\Phi)<(3b+\varepsilon/4)\ln2$. Take short decompositions $\hat\Phi^{\otimes n}=\sum_{i\le m_n}T_i$ (Lemma~\ref{lem:envelope}(c)) with $c_\lambda(T_i)\le(3b+\varepsilon/4)n\ln2+o(n)$. Let $Z_n$ be the sum of the $T_i$ with $H_\C(T_i)\le(3b+\varepsilon/2)n\ln2$ and $E_n$ the sum of the rest. Then $H_\C(Z_n)\le(3b+\varepsilon/2)n\ln2+\frac32\ln m_n\le(3b+\varepsilon)n\ln2$ for large $n$. Each term of $E_n$ has $\lambda\ln\|T_i\|\le-\frac\varepsilon4n\ln2+o(n)$, so $\|\hat\Phi^{\otimes n}-Z_n\|=\|E_n\|\le2^{-\varepsilon n/(4\lambda)+o(n)}\le2^{-\gamma n}$ with $\gamma=\varepsilon/(5\lambda)$. As $\varepsilon$ was arbitrary, (2) fails.
\end{proof}

\begin{corollary}\label{cor:lambda}
Assume (A0). If condition (1) of Theorem~\ref{thm:lambda} holds for a unit vector $\Phi$ that a Clifford$+T$ circuit prepares exactly with $C_T$ gates $T^{\pm1}$, then there are $\delta_0,c_0>0$ with $\chi_{\delta_0}(\ket T^{\otimes n})\ge2^{c_0n-O(1)}$ for all $n$. For a Clifford$+\mathrm{CCZ}$ circuit the same holds for $\ket{\mathrm{CCZ}}$.
\end{corollary}
\begin{proof}
Take $\varepsilon,\delta_0$ from (3). If $u=\sum_{j\le k}c_j\sigma_j$ has $\|u-\Phi^{\otimes n}\|\le\delta_0$, then $Z=\hat u$ satisfies $\|Z-\hat\Phi^{\otimes n}\|_F\le\delta_0$ (Lemma~\ref{lem:lift}), and $H_\C(Z)\le3bn\ln2+\frac32\ln k$ (Lemma~\ref{lem:HC}). So $k>2^{2\varepsilon n/3}$ for large $n$. The circuit must contain a non-Clifford gate by Lemma~\ref{lem:cheap} and (3). Apply Lemma~\ref{lem:inject} with $\lfloor n/C_T\rfloor$ witness copies, or use the corresponding CCZ count.
\end{proof}

\begin{remark}
(i) Theorem~\ref{thm:lambda} and Corollary~\ref{cor:lambda} do not use the product inequality of \cite{AC}, only the geometric functional and scalar extension. We did not assume a complex analogue of \cite[Lemma~A.10]{AC}.
(ii) For comparison, on a matrix $M$ with $\|M\|_F=1$ and singular values $\sigma_i$, at two points at unit distance, every functional of Theorem~A.1(2) of \cite{AC} at infinity is forced by unitary invariance and the direct-sum rule $\soft_{1+\lambda/2}$ to equal $(1+\frac\lambda2)\ln\sum_i\sigma_i^{2\lambda/(2+\lambda)}$. This is the R\'enyi entropy of order $\lambda/(2+\lambda)$ of $(\sigma_i^2)$, and it tends to the entanglement entropy as $\lambda\to\infty$. Whether the three-party large-$\lambda$ limit on lifted tables stays above $3b\ln2$ remains open. A local-entropy upper bound is not automatic, since $H$ can exceed $\frac12\sum_x\ln\dim_x$ on the triangle (Proposition~\ref{prop:expensive}).
\end{remark}

\section{Open problems}

\begin{enumerate}
\item \emph{Large-$\lambda$ behavior.} Is there a Clifford$+T$ (or dyadic) unit vector $\Phi$ with $\liminf_{\lambda\to\infty}p_\lambda(\hat\Phi)>3b\ln2$? By Theorem~\ref{thm:lambda} and Corollary~\ref{cor:lambda}, a positive answer gives an exponential lower bound on $\chi_{\delta_0}(\ket T^{\otimes n})$ at a constant error $\delta_0$. A negative answer for all $\Phi$ would rule out this particular criterion.
\item \emph{Effective constants.} Find explicit $(a,c)$ in Theorem~\ref{thm:main}. This requires a certified lower bound on $H(\hat\Phi)$ for a concrete table, valid for the minimal modular functional of \cite[Lemma~A.5]{AC}, for instance a universal bound valid for every planar geometric functional. It would answer \cite[Problem~58]{KS} effectively at the scale $2^{-O(n)}$. By Proposition~\ref{prop:ks}, constants obtained by our method would still satisfy $a/c>25$ (and $a/c>6$ for every choice of $\lambda$).
\item \emph{Constant error.} Prove $\chi_\delta(\ket T^{\otimes n})=\omega(n^2/\ln n)$ for some fixed $\delta\in(0,1)$. By Theorem~\ref{thm:flat} and Proposition~\ref{prop:ks}, neither the flat-target robust theorems of \cite{ATG} nor the single-exponential bound of Theorem~\ref{thm:main} combined with \cite[Theorem~8]{KS} can do this. One possible approach is a robust lower bound for a target that is not a product of shared indices.
\end{enumerate}

\begingroup\small\raggedright

\endgroup
\end{document}